\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,positioning}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!40!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalize,nameinlink]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{fact}[theorem]{Fact}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\crefname{fact}{Fact}{Facts}
\makeatletter
\g@addto@macro\UrlBreaks{\do\.\do\_}
\makeatother
\newcommand{\lean}[1]{\nolinkurl{#1}}
\crefname{claim}{Claim}{Claims}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/claim/begin}{\crefalias{theorem}{claim}}
\AddToHook{env/fact/begin}{\crefalias{theorem}{fact}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{appendix}{Appendix}{Appendices}

\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cJ}{\mathcal{J}}

\newcommand{\cX}{\mathcal{X}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\eps}{\varepsilon}
\newcommand{\MG}{M_G}
\newcommand{\Mbar}{\overline{M}}
\newcommand{\Mhat}{\widehat{M}}

\newcommand{\parent}{\operatorname{pa}}
\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\lev}{lev}
\DeclareMathOperator{\depth}{depth}
\DeclareMathOperator{\cost}{cost}

\allowdisplaybreaks[1]
\title{Estimating the Size of a Greedy Maximal Independent Set\\
Requires $n^{4/3-o(1)}$ Adjacency Matrix Queries}
\author{Jakub Tarnawski\\
Microsoft Research\\
\texttt{jatarnaw@microsoft.com}}
\date{}

\begin{document}

\maketitle

\begin{abstract}
An \emph{independent set} in a graph is a set of pairwise non-adjacent vertices; it is \emph{maximal} if no further vertex can be added to it. Scanning the vertices in a given order and keeping each vertex that has no previously kept neighbor produces a maximal independent set, the \emph{greedy set} of that order. We study how many \emph{adjacency queries}---questions of the form ``are vertices $u$ and $v$ adjacent?''---a randomized algorithm must ask in order to estimate the size of such a set in an $n$-vertex graph. Recent algorithms output an order of the vertices together with an estimate of the size of its greedy set that is accurate up to a factor $1+\varepsilon$, using $\widetilde{O}(n^{4/3})$ queries for any fixed $\varepsilon>0$.

We prove that this is optimal up to a factor $n^{o(1)}$. Fix any $A>1$ and any success probability greater than $1/2$. Every algorithm that outputs an order together with a number lying between the size of the greedy set of that order and $A$ times this size must, on some $n$-vertex graph of maximum degree $O(n^{1/3})$, ask $n^{4/3}\exp(-O(\sqrt{\log n \log\log n}))$ queries in expectation. This holds even though the algorithm may choose the order after all of its queries have been answered. The same bound holds for estimating the average size of the greedy set of a uniformly random order.

The proof compares two random graphs whose vertices carry hidden labels. The two graphs differ only in a weak dependence of some edge probabilities on the labels of the endpoints. The greedy scan amplifies this weak dependence into a large difference in the size of the greedy set, yet it is almost invisible to the queries.

We stress that our method gives no lower bound for estimating the size of \emph{some} maximal independent set without specifying which one. This is because both random graphs typically contain a maximal independent set of nearly the same size.

The result has been formally verified in the Lean proof assistant.
\end{abstract}

\vspace{3ex}
\noindent{\small\textbf{AI Disclosure.}\quad The human author has tried to solve the problem for several months, using a custom harness involving multiple frontier models from OpenAI, Anthropic and Google. After GPT 6.3 Astra was added to the harness, it managed to find the lower bound.
It produced a 19-page but very terse writeup. GPT 6.2 Sol was then used to create a Lean formalization of this. The final writeup was produced by Claude Opus 5.5, asked to trace the Lean proof and write a paper based on it.
A round of multi-model reviews (GPT~6.3 Astra, Gemini Carbon~4, Claude Opus~5.5) led to improvements in attribution and presentation.
The environment used to access all the above models was GitHub Copilot.\par}

\newpage
\tableofcontents
\newpage

%=============================================================================
\section{Introduction}\label{sec:intro}
%=============================================================================

An \emph{independent set} in a graph is a set of vertices no two of which are
adjacent; it is \emph{maximal} if every vertex outside it has a neighbor
inside it. We abbreviate ``maximal independent set'' as \emph{MIS}. We do not
require maximum cardinality: in a star, both the center alone and the set of
all leaves are maximal. Maximal independent sets are a basic object of
algorithm design. Computing one is the prototypical symmetry-breaking problem
in parallel and distributed computing~\cite{Luby86,AlonBI86}, and MISs are a
standard subroutine in algorithms for matching, vertex cover, clustering and
network design (see, e.g.,~\cite{YoshidaYI12,OnakRRR12,MahabadiRTV26}). In
contrast to a maximum independent set, which is hard even to
approximate~\cite{Hastad99}, an MIS is easy to find: scan the vertices in any
order and keep a vertex whenever it has no previously kept neighbor. The kept
vertices form an MIS, which we call the \emph{greedy set} of the order.
Conversely, every MIS is the greedy set of some order: list its members first.

This paper is about \emph{sublinear} algorithms, which read only a small part
of their input. We work in the \emph{adjacency-matrix model}: the algorithm
knows the vertex set $[n]=\{1,\dots,n\}$ and may ask \emph{adjacency queries}
(``are $u$ and $v$ adjacent?''), adaptively and using randomness; its cost is
the number of queries. Such an algorithm cannot output an MIS: Assadi, Chen
and Khanna~\cite{AssadiCK19} showed that this requires $\Omega(n^2)$ queries.
For example, if the graph has a single edge, placed at a uniformly random
pair, then every MIS omits one of its two endpoints, and locating the edge
takes $\Omega(n^2)$ queries. Instead, one asks for an estimate of the
\emph{size} of an MIS.

\paragraph{Prior algorithms.} Nguyen and Onak~\cite{NguyenO08} introduced the
idea of locally simulating the greedy scan of a uniformly random order: to
decide whether a vertex $v$ belongs to the greedy set, decide recursively
whether some neighbor of $v$ that precedes it in the order belongs to the
greedy set. Yoshida, Yamamoto and Ito~\cite{YoshidaYI09,YoshidaYI12} showed
that if the earlier neighbors are examined in increasing order of rank, then
the expected number of recursive calls, averaged over the order and the
starting vertex, is at most $1+m/n$ for a graph with $m$ edges. Together with
the framework of Parnas and Ron~\cite{ParnasR07} for simulating distributed
algorithms, these ideas underlie much of the work on estimating the sizes of
maximal matchings and vertex covers in sublinear
time~\cite{OnakRRR12,Behnezhad21}, and on local computation algorithms for
MIS~\cite{RubinfeldTVX11,AlonRVX12,Ghaffari22}. Most of these algorithms are
designed for graphs accessed through adjacency lists. In the adjacency-matrix
model even listing the neighbors of a single vertex costs about $n$ queries;
nevertheless, Behnezhad~\cite{Behnezhad21} estimates the size of a maximum
matching up to a factor $2$ and an additive error $\eps n$ with
$\widetilde{O}(n/\eps^3)$ adjacency-matrix queries, where $\widetilde{O}$
hides polylogarithmic factors.

The first sublinear algorithm for estimating MIS size in the adjacency-matrix
model was given only recently, by Mahabadi, Roghani, Tarnawski and
Vakilian~\cite{MahabadiRTV26}, who were motivated by an application to metric
Steiner forest. A key ingredient is an implementation of the recursive
membership test in the adjacency-matrix model that uses $O(n)$ queries in
expectation, for a uniformly random vertex and a uniformly random order; by
sampling vertices, this alone estimates the size of the greedy set of a random
order up to an additive error $\eps n$ with $O(n/\eps^2)$ queries.
Multiplicative estimates are harder when the greedy set is small. The
algorithm of~\cite{MahabadiRTV26} estimates, up to a factor $1+\eps$, the size
of the greedy set of a random order, and runs in time
$\widetilde{O}(n^{3/2}/\eps^2)$. Kiss and Kooroshnezhad~\cite{KissK26} and,
independently, Mahabadi and Tarnawski~\cite{MahabadiT26} improved the running
time to $\widetilde{O}(n^{4/3}/\eps^2)$. Both improvements first compute an
initial part of the greedy scan of a random order explicitly, and then
estimate the size of the rest of the greedy set by sampling, using a recursive
membership test. The test is cheap because of a well-known property of random
orders~\cite{BlellochFS12,BehnezhadDHSS19}: once the first $t$ vertices of a
random order have been scanned, the vertices that have no accepted neighbor
yet induce, with high probability, a graph of maximum degree $O((n/t)\log n)$.
In~\cite{MahabadiT26}, for instance, scanning the first $t$ vertices costs
$O(t^2)$ queries (each of them is compared with the at most $t$ accepted
vertices), and the second stage then costs about $n^2/t$ queries, up to
logarithmic factors; the two costs balance at $t=n^{2/3}$, where the remaining
candidates induce a graph of maximum degree $O(n^{1/3}\log n)$. Can one go
further, say to $n^{1.3}$ queries, perhaps by choosing an especially convenient
order? To our knowledge, no lower bound better than an easy $\Omega(n)$ was
known.\footnote{Compare the empty graph, in which every MIS has $n$ vertices,
with a disjoint union of $n/c$ cliques of size $c>A$ on a random partition of
the vertices, in which every MIS has $n/c$ vertices. To tell them apart one
must find an edge, which takes $\Omega(n/c)$ queries.}

\paragraph{Which independent set?} A graph has many MISs, of different sizes,
so ``estimating the size of an MIS'' can be made precise in several ways. For
an order $\pi$ of the vertices (a permutation of $[n]$) write $\MG(\pi)$ for
the size of the greedy set of $\pi$. For $A\ge1$ and $M>0$, we call a number
$\Mhat$ an \emph{$A$-estimate} of $M$ if $M\le\Mhat\le AM$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Ordered target:} output an order $\pi$ together with an
$A$-estimate of $\MG(\pi)$.
\item \emph{Mean target:} output an $A$-estimate of the mean
$\Mbar(G)=\E_\pi[\MG(\pi)]$, where $\pi$ is a uniformly random order.
\item \emph{Existential target:} output a number that is an $A$-estimate of
$|I|$ for \emph{some} MIS $I$ of $G$. Here $I$ need not be specified in any
way, not even implicitly.
\end{enumerate}
The algorithms of~\cite{MahabadiRTV26,KissK26,MahabadiT26} solve the ordered
target: each of their trials draws a uniformly random order using the coins of
the algorithm and estimates the size of its greedy set, and
\cite{MahabadiT26} states its guarantee explicitly in this form. (To bound the
running time, \cite{MahabadiT26} runs several independent trials and reports
the first one to finish, so the reported order need not be uniformly random.)
The order need not be written down: it suffices that it is determined by the
coins and the answers. We allow the order to depend on the answers in an
arbitrary way. This makes the ordered target quite permissive: an algorithm
that identifies \emph{any} MIS $I$ from its answers and coins, and estimates
$|I|$, solves it by listing the members of $I$ first. What matters is that the
order is determined by the coins and the answers: an algorithm that estimates
the size of an MIS chosen by some other rule, which may depend on parts of the
graph that were never queried, does not in general solve the ordered target.
The existential target is what the reductions from metric Steiner forest
in~\cite{MahabadiRTV26} and from bicriteria metric $k$-center
in~\cite{KissK26} actually require. (For metric Steiner forest itself,
however, Mahabadi and Tarnawski~\cite{MahabadiT26} also gave an estimator of the
optimal cost that runs in nearly linear time and bypasses this reduction, and
MIS, altogether.)

\subsection{Our results}

For $n\ge 2$ let $\cG_n$ be the class of graphs on $[n]$ of maximum degree at
most $2n^{1/3}$ in which every MIS $I$ satisfies
\begin{equation}\label{eq:promise}
  \frac{n}{2n^{1/3}+1}\;\le\;|I|\;\le\;24\,n^{2/3}(\ln n)^7 .
\end{equation}
(The lower bound in~\eqref{eq:promise} holds automatically, since every vertex
is in $I$ or adjacent to it.) Logarithms are natural throughout.

\begin{theorem}[Main theorem]\label{thm:main}
Fix $A>1$ and $0<\delta\le 1/2$. For all sufficiently large $n$ the following
holds. Let $\mathsf{Alg}$ be a randomized algorithm in the adjacency-matrix
model that, on every graph $G\in\cG_n$, outputs an order $\pi$ and a number
$\Mhat$ such that $\MG(\pi)\le\Mhat\le A\,\MG(\pi)$ with probability at least
$1/2+\delta$. Then there is a graph $G\in\cG_n$ on which the expected number of
queries of $\mathsf{Alg}$ exceeds
\[
  \frac{\delta}{4}\, n^{4/3}\exp\Bigl(-25\sqrt{\ln n\,\ln\ln n}\Bigr).
\]
More precisely, for every integer $k$ with $2\le k\le\sqrt{\ln n/\ln\ln n}$ there
is a graph $G\in\cG_n$ on which the expected number of queries exceeds
$\frac{\delta}{4}\,n^{4/3-1/(2k)}(\ln n)^{-24k}$.
\end{theorem}

The threshold for ``sufficiently large'' depends only on $A$ and $\delta$. We
have made no attempt to optimize it, and the constants in our proof make it
very large (for instance, the formal proof of \cref{lem:passage} assumes
$\ln n\ge4.6\cdot10^{8}$); the theorem is an asymptotic statement. We make a
few further remarks.
\begin{itemize}
\item The bound matches the algorithms of~\cite{KissK26,MahabadiT26}, which
succeed with high probability, up to a factor $n^{o(1)}$.\footnote{With success
probability exactly $1$ the problem is harder: on $\cG_n$ its query complexity is
then $n^{5/3}$ up to logarithmic factors. Scanning any fixed order and testing
each vertex against the previously accepted ones uses at most
$n\cdot24n^{2/3}(\ln n)^7$ queries. Conversely, the random graph $G(n,n^{-2/3})$
lies in $\cG_n$ with high probability and has no independent set of
$6n^{2/3}\ln n$ vertices. On it, an algorithm that has found fewer than $n/3$
edges has received only negative answers for at least $n/3$ vertices; isolating
$n^{2/3}(\ln n)^2$ of them gives a graph in $\cG_n$ with the same answers, on
which every MIS is more than $A$ times larger than every MIS of the original
graph, so the output cannot be correct on both graphs. Since every new query is
an edge with probability $n^{-2/3}$, finding $n/3$ edges takes $\Omega(n^{5/3})$
queries with constant probability.} In particular, no
algorithm with success probability bounded away from $1/2$ achieves
$n^{4/3-c}$ queries for a constant $c>0$, even for a large constant factor $A$.
Note that this is a bound on the exponent; it is not an $\Omega(n^{4/3})$ bound.
\item The approximation factor $A$ may even grow with $n$. The proof uses $A$
only through the inequality $78Ak\le\ln n$, so the conclusions of \cref{thm:main}
and \cref{cor:mean-intro} below hold for every $A\le\ln n/(78k)$, with a
threshold for $n$ that depends only on $\delta$; for the choice of $k$ in the
first bound of \cref{thm:main}, this allows every $A\le\sqrt{\ln n\,\ln\ln n}/78$.
(This extension is not part of the formalization.)
\item The algorithm may choose the order after seeing all of its answers, it
may fail with probability almost $1/2$, its number of queries is only bounded
in expectation, and it only needs to be correct on the restricted class
$\cG_n$, which consists of graphs with $O(n^{4/3})$ edges. The maximum degree
$2n^{1/3}$ of these graphs is, up to a logarithmic factor, the maximum degree
of the remaining candidates after the first stage of the algorithm
of~\cite{MahabadiT26}.
\item Two-sided guarantees are covered as well: if $\MG(\pi)/B\le\Mhat\le
B\,\MG(\pi)$, then $B\Mhat$ is a $B^2$-estimate of $\MG(\pi)$.
\end{itemize}

\begin{corollary}[Mean target]\label{cor:mean-intro}
The conclusion of \cref{thm:main} also holds for randomized algorithms that,
on every $G\in\cG_n$, output with probability at least $1/2+\delta$ an
$A$-estimate of $\Mbar(G)$.
\end{corollary}

On the class $\cG_n$ both bounds are tight up to a factor $n^{o(1)}$, even for a
simple sampling algorithm (this remark is not part of the formalization). The
membership test of~\cite{MahabadiRTV26} uses $O(n)$ queries in expectation for a
uniformly random vertex and a uniformly random order, and on $\cG_n$ the greedy
set of every order has at least $n^{2/3}/3$ vertices. Hence $O(n^{1/3}/\eps^2)$
independent samples, and $O(n^{4/3}/\eps^2)$ queries in expectation, suffice to
estimate within a factor $1+\eps$, with constant success probability, either the
mean $\Mbar(G)$ (using a fresh random order for every sample) or the size of the
greedy set of a single random order (using the same order for all samples).

The existential target behaves differently. Our two hard distributions both
contain, with high probability, an MIS of size $(1+o(1))\,n^{2/3}(\ln n)^7/6$,
so a fixed number computed from $n$ alone is a valid answer for the existential
target under both distributions (\cref{prop:common}). The lower bound of
\cref{thm:main} therefore depends essentially on the fact that the algorithm
must commit to a specific MIS, through the order it outputs. Whether the
existential target can be solved with substantially fewer queries remains an
interesting open question.

\subsection{Overview of the proof}\label{sec:overview}

\paragraph{The two-point method.} We construct two probability distributions
over graphs in $\cG_n$, the \emph{null} distribution $\cD_0$ and the
\emph{alternative} $\cD_H$, together with a query budget $q=n^{4/3-o(1)}$, such
that every deterministic algorithm that asks at most $q$ queries satisfies two
properties:
\begin{itemize}
\item \emph{Separation:} the greedy set of the order it outputs has, with high
probability, at most $O(k(\ln n)^3)\,n^{2/3}$ vertices under $\cD_0$ and at
least $(\ln n)^5 n^{2/3}$ vertices under $\cD_H$. Here $k$ is the integer
parameter of \cref{thm:main}; it will be the number of levels of the
construction.
\item \emph{Indistinguishability:} the answers it receives have almost the same
distribution under $\cD_0$ and $\cD_H$; any yes/no decision based on them is
made with probabilities differing by $O(1/\ln n)$ under the two distributions.
\end{itemize}
Since $k\le\sqrt{\ln n}$, an $A$-estimate with $A=O(1)$ would distinguish the
two distributions by comparing $\Mhat$ with $(\ln n)^4n^{2/3}$, contradicting
indistinguishability. This is Le Cam's two-point method~\cite{LeCam73,Yu97}.
Averaging over the random coins of the algorithm (the easy direction of Yao's
principle~\cite{Yao77}) and truncating long runs then yields
\cref{thm:main}.

The separation property has an unusual feature: the algorithm influences the
very quantity it estimates. We need a statement about the order that the
algorithm itself chooses from its answers. A statement about each fixed order
would not suffice, and a statement about all orders simultaneously would be
false: both distributions contain an MIS of size about $n^{2/3}(\ln n)^7$.

\paragraph{The construction.} Both distributions are stochastic block
models~\cite{HollandLL83}: every vertex receives a hidden \emph{type}, and given
the types, the edges are independent, with probabilities depending on the
types of their endpoints. A type consists of a \emph{level}
$i\in\{0,1,\dots,k\}$, where $k$ is the parameter of \cref{thm:main}, and a
\emph{sign} in $\{+,-\}$. Level $0$ contains almost
all vertices, all with sign $+$. Level $i\ge1$ contains about $ns^i$ vertices,
where $s=n^{-1/(6k)}$, each with a uniformly random sign; the top level $k$ thus
has about $n^{5/6}$ vertices. Two vertices are adjacent with probability $pW$,
where $p=n^{-2/3}$ and the factor $W\in[0,1]$ depends on the two types (see
\cref{fig:construction}):
\begin{itemize}
\item within a level, vertices of opposite signs are adjacent with probability
$p$, and vertices of equal signs with the much smaller probability $pc_i$,
where $c_i=(\ln n)^{-2}$ below the top level and $c_k=(\ln n)^{-6}$;
\item between consecutive levels, $W=a(1-\gamma uv)$, where $a=(\ln n)^{-4}$ and
$u,v\in\{\pm1\}$ are the two signs; thus opposite signs are slightly more
likely to be adjacent, by a relative \emph{bias} $\gamma$. We use
$\gamma=\theta=(\ln n)^{10}s$ for every pair of consecutive levels except the
top pair $(k-1,k)$;
\item for the top pair, $\gamma=0$ under $\cD_0$ and $\gamma=H=(\ln
n)^{10}s^k=(\ln n)^{10}n^{-1/6}$ under $\cD_H$.
\end{itemize}
This is the only difference between the two distributions. All other pairs of
levels are never adjacent.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw,minimum height=0.5cm,inner sep=1pt},
  lab/.style={font=\small}]
  \node[box,minimum width=5.6cm,fill=gray!12] at (0,0) {$+$};
  \node[box,minimum width=1.7cm,fill=blue!10] at (-0.9,1.1) {$+$};
  \node[box,minimum width=1.7cm,fill=red!10] at (0.9,1.1) {$-$};
  \node at (0,2.05) {$\vdots$};
  \node[box,minimum width=1.15cm,fill=blue!10] at (-0.63,2.9) {$+$};
  \node[box,minimum width=1.15cm,fill=red!10] at (0.63,2.9) {$-$};
  \node[box,minimum width=0.75cm,fill=blue!10] at (-0.43,4.0) {$+$};
  \node[box,minimum width=0.75cm,fill=red!10] at (0.43,4.0) {$-$};
  \foreach \y/\t in {0/{level $0$}, 1.1/{level $1$}, 2.9/{level $k-1$}, 4.0/{level $k$}}
    \node[lab,anchor=east] at (-3.1,\y) {\t};
  \foreach \y/\t in {0/{$\approx n$ vertices}, 1.1/{$\approx ns$}, 2.9/{$\approx ns^{k-1}$}, 4.0/{$\approx ns^k=n^{5/6}$}}
    \node[lab,anchor=west] at (3.1,\y) {\t};
\end{tikzpicture}

\medskip
{\small
\begin{tabular}{lll}
\toprule
pair of vertices & edge probability & \\
\midrule
same level $i$, equal signs & $p\,c_i$ & $c_i=(\ln n)^{-2}$ for $i<k$, $c_k=(\ln n)^{-6}$\\
same level, opposite signs & $p$ & \\
levels $j-1$ and $j$, signs $u,v$ & $p\,a\,(1-\gamma_j\,uv)$ & $a=(\ln n)^{-4}$; $\gamma_j=\theta$ for $j<k$;\\
 & & $\gamma_k=0$ under $\cD_0$, $\gamma_k=H$ under $\cD_H$\\
all other pairs & $0$ & \\
\bottomrule
\end{tabular}}
\caption{The block model. Top: the classes of vertices of each level and sign;
the widths of the boxes indicate their sizes, and $s=n^{-1/(6k)}$. Bottom: the
edge probabilities, with $p=n^{-2/3}$. Opposite signs are slightly more likely to
be adjacent across consecutive levels. The two distributions differ only in the
bias $\gamma_k$ between the top two levels.}
\label{fig:construction}
\end{figure}

\paragraph{The greedy scan amplifies a weak bias.} Consider the greedy scan of
an order, and for intuition think of a uniformly random order. The level-$0$
vertices, which are almost all of the graph, quickly produce many accepted
vertices, all of sign $+$. A level-$1$ vertex of sign $+$ is slightly less
likely than one of sign $-$ to be adjacent to them, because of the bias
$\theta$, and hence slightly more likely to be accepted. Within level $1$, an
accepted vertex of sign $+$ blocks a fraction $p$ of the later vertices of sign
$-$, but only a fraction $pc_1\ll p$ of the later vertices of sign $+$. So as
soon as one sign is ahead by about $1/p$ acceptances, it shuts the other sign
out for good. The levels are separated in time: level $i+1$ has a factor $s$
fewer vertices than level $i$, so in the scan it becomes active only much
later, when level $i$ already has a clear winner. This winner biases level
$i+1$ in the same way, and so on up the hierarchy. Under $\cD_H$ the bias
reaches the top level, whose winning sign then accumulates at least $(\ln
n)^5/p$ acceptances (its vertices are only sparsely connected to each other).
Under $\cD_0$ the top level has no bias; its two signs compete evenly, and
together contribute only $O(\ln n/p)$ acceptances.

To make this rigorous for the order chosen by the algorithm, we analyze the
scan in that order while conditioning on everything that the algorithm has
seen. The algorithm \emph{touches} few vertices (in a sense made precise
in \cref{sec:hits}); when the turn of an untouched vertex comes, it behaves like
a fresh random vertex, and the probability that it is accepted can be computed
exactly. We follow a few quantities for each level through their \emph{drift},
the expected change in one step of the scan, and control the fluctuations by
martingale concentration. The analysis rests on an exact identity
(\cref{lem:cancel}). Consider the probabilities that a fresh vertex of sign $+$
and a fresh vertex of sign $-$ at level $i$ avoid the accepted vertices of their
own level, and divide both by the factor that they have in common. The
difference of the two normalized probabilities, which we call the
\emph{availability gap}, has a drift that is \emph{exactly} proportional to the
bias coming from the neighboring levels, with no contribution from the
competition inside level $i$. Internal competition thus amplifies an existing
imbalance but creates no drift of its own. Under $\cD_0$ the availability gap
of the top level therefore only fluctuates, and the top level is so sparse that
over the whole scan these fluctuations add up to a lead of only $O(\ln n/p)$
acceptances. This holds with high probability for the order chosen by the
algorithm, though not for all orders simultaneously.

\paragraph{The queries barely see the bias.} The bias concerns the hidden
signs at the top two levels. Most query answers are non-edges, and non-edges,
too, carry information about types. Following Azarmehr, Behnezhad, Roghani and
Rubinstein~\cite{AzarmehrBRR25}, we sample each pair in two stages. First the
pair becomes a \emph{hit} (a ``pseudo-edge'' in the terminology
of~\cite{AzarmehrBRR25}) with probability $p$, independently of all types; then
a hit becomes an edge with probability $W$. A pair that is not a hit is a
non-edge regardless of the types, so only hits are informative. An algorithm
asking $q$ queries sees about $pq$ hits and touches few vertices at each high
level.

We then let an \emph{observer} watch the run of the algorithm and record
extra information (\cref{sec:oracle}): all the levels; the hit coin of every
queried pair; on each hit, a noisy product of the two signs from which the edge
is generated; and, at certain moments, signs outright. The algorithm itself does
not see this information, so its queries are unchanged, and any decision of the
algorithm is a function of the observer's record; hence it suffices to show
that the record is nearly identically distributed under the two distributions.
The extra information is chosen so that the posterior distribution of the
hidden signs keeps a simple form: up to
normalization it is a product of factors $(1+\beta\,\xi\xi')$ over the links of a
\emph{forest} on the hidden signs $\xi$, with $|\beta|\le\theta$, and only links
between the top two levels depend on the unknown bias. Information about the
bias must therefore travel along chains of links, and each link of strength
$\theta$ damps it by a factor $\theta^2$---the squared-correlation phenomenon
familiar from broadcasting on trees~\cite{KestenS66,EvansKPS00}. We measure
information by the Fisher information with respect to the top-level bias,
which is additive over an adaptive sequence of observations. The main
difficulty is that observations in many different branches of the forest may
all build up sensitivity at a common ancestor, so that their contributions
could add up coherently. We handle this with a rule that discloses an ancestor
once enough observations have accumulated below it, and with a potential
function showing that accumulated sensitivity can be used only once
(\cref{sec:info}).

\paragraph{Where the exponent $4/3$ comes from.} The following heuristic
explains the budget; we ignore logarithmic factors. Suppose that typical
degrees are $d=np$, with $d$ still to be chosen, and that the top level is a
fraction $z_k$ of all vertices. Two constraints compete.
\begin{itemize}
\item \emph{The algorithm must not steer the scan.} With $q$ queries the
algorithm sees about $pq$ hits, and may learn the types of about $pq\,z_k$
top-level vertices. By placing them early in its order, it can create an
imbalance of about $p\cdot pq\,z_k=p^2q\,z_k$ between the availabilities of the
two top-level signs (in units in which an imbalance of order one shuts the
weaker sign out). A fresh top-level vertex arrives at each step of the scan
with probability $z_k$, so over the $n$ steps this imbalance is integrated to a
change of about $np\,z_k\cdot p^2q\,z_k=p^2q\cdot dz_k^2$ in the number of accepted
top-level vertices, measured in units of $1/p$. A genuine top bias $\gamma$ acts
like an imbalance of order $\gamma$ and changes this number by about
$np\,z_k\gamma=dz_k\gamma$. We take $\gamma\approx z_k$ and $dz_k^2=1$: then the signal
is of order one (up to logarithmic factors), while the influence of the
algorithm is of order $p^2q$. This requires $q\lesssim p^{-2}=n^2/d^2$.
\item \emph{The algorithm must not detect the bias.} Even if it learned the
signs of all of the roughly $pq\,s$ level-$1$ vertices that it touches, each
of them is connected to the top level only through a chain of links of
strengths $\theta,\dots,\theta,H$, along which the squared correlation is about
$\theta^{2(k-2)}H^2\approx s^{4k-4}$ (as $H\approx s^k$ and $\theta\approx s$).
Charging this to each touched level-$1$ vertex suggests a total information of
about $pq\,s\cdot s^{4k-4}=pq\,s^{4k-3}$. Since $s^{4k}=z_k^4=d^{-2}$, this is
small when $q\lesssim d^2s^3/p\approx nd$.
\end{itemize}
Balancing $n^2/d^2$ against $nd$ gives $d=n^{1/3}$ and $q\approx n^{4/3}$.
Interestingly, the same two quantities govern the algorithm
of~\cite{MahabadiT26} described earlier: a prefix of length $t=n/d$ leaves
remaining candidates of degree about $d$, and the two stages then cost about
$t^2=n^2/d^2$ and $n^2/t=nd$ queries.
Increasing the number $k$ of levels brings the loss $s^3=n^{-1/(2k)}$ closer to
one, at the expense of logarithmic factors whose number grows with $k$; a
choice of $k$ of order $\sqrt{\ln n/\ln\ln n}$ makes both losses of the form
$\exp(O(\sqrt{\ln n\,\ln\ln n}))$. The bulk of
the proof consists of showing that adaptivity, the many branches of the forest,
and repeated observations of the same signs do not spoil these heuristics.

\paragraph{The existential target.} Under both distributions, the plus
vertices of the top level form a sparse random graph in which the greedy scan
(in any fixed order) accepts about $n^{2/3}(\ln n)^7/6$ vertices; completing
this to an MIS adds few vertices. Exhibiting this MIS, however, requires
knowing the hidden types, which the algorithm cannot learn. This is why the
existential target escapes our lower bound.

\subsection{Related work}

\paragraph{Query lower bounds for graph estimation.} Lower bounds for
sublinear estimation problems on graphs are much better understood in the
adjacency-list model, where a query asks for the $j$-th neighbor of a vertex.
There, Behnezhad, Roghani and Rubinstein~\cite{BehnezhadRR23a} proved the
first superlinear lower bound for estimating the size of a maximum matching,
using correlation decay, which had not been used in sublinear lower bounds
before; subsequent work~\cite{BehnezhadRR23,BehnezhadRR24} established much
stronger lower bounds. In the adjacency-matrix model, an algorithm can learn the
whole subgraph induced by a small vertex set, and it learns non-edges as well as
edges; both features make lower bounds harder. Azarmehr, Behnezhad, Roghani and
Rubinstein~\cite{AzarmehrBRR25} proved the first superlinear lower bound for
estimating maximum matching size in this model, showing that the algorithm of
Bhattacharya, Kiss and Saranurak~\cite{BhattacharyaKS23} is essentially optimal.
Their notion of pseudo-edges, which neutralizes the information carried by
non-edges, is a key ingredient of our proof.

Several other features of our argument have precursors in this line of work.
The constructions of~\cite{BehnezhadRR24,AzarmehrBRR25} are recursive
hierarchies of levels, designed so that the advantage of the algorithm
decreases as it explores deeper levels; in~\cite{AzarmehrBRR25} the deeper
levels have sparser pseudo-edges. These works also single out discoveries that
close a cycle or join two vertices already reached by the algorithm (the
``spoiler vertices'' of~\cite{AzarmehrBRR25}, whose number is bounded through
the number of such pairs; compare \cref{lem:hits}(c)), as well as vertices whose
explored neighborhoods grow too large. Away from such ``spoiled'' vertices the
explored structure is a forest, as already in~\cite{BehnezhadRR23a}. We handle
the corresponding events differently: instead of excluding them, we disclose the
signs involved and charge these disclosures to the information budget, which
keeps the posterior distribution of all hidden signs on a forest
(\cref{sec:oracle,sec:info}). Finally, \cite[Section~2.3]{AzarmehrBRR25}
considers the simple two-stage sampling that we use (\cref{sec:pseudo}) and
rejects it for their construction, because there the degrees of vertices with
different hidden labels have different variances. No such correction is needed
here, since our bound on the information covers everything that the algorithm
observes. We are not aware of previous lower bounds for estimating the size of a
maximal independent set beyond the easy linear one.

\paragraph{What is new.} Besides the standard tools of \cref{sec:prelim} (the
two-point method, Yao's principle, concentration inequalities, Fisher
information with its chain rule, and the sum-product recursion), our proof
builds on the pseudo-edges of~\cite{AzarmehrBRR25}, on hierarchies of levels as
in~\cite{BehnezhadRR24,AzarmehrBRR25}, and on correlation decay as
in~\cite{BehnezhadRR23a}. The new ingredients are the following.
\begin{itemize}
\item \emph{The problem.} To our knowledge, this is the first superlinear query
lower bound for estimating the size of a maximal independent set. It applies to
the ordered target, where the algorithm itself chooses, after seeing all of its
answers, the order whose greedy set it estimates.
\item \emph{Amplification by the greedy scan.} In our construction, the greedy
scan itself turns a weak bias between consecutive levels into a large difference
in the size of the greedy set. So a single block model with $k$ levels suffices,
without the recursive embedding of whole instances used
in~\cite{BehnezhadRR24,AzarmehrBRR25}, and the number of levels can grow
with~$n$.
\item \emph{The scan in an adversarial order.} We analyze the greedy scan in the
order chosen by the algorithm through drifts computed from the actual counts. A
key tool is an exact cancellation for the availability gap (\cref{lem:cancel}),
a version of a classical urn martingale.
\item \emph{Keeping the posterior on a forest.} Instead of excluding the events
that would spoil a forest structure, we disclose the signs involved, so the
posterior of all hidden signs stays on a forest. We then bound the Fisher
information of these adaptive disclosures in two ways. Loads limit how often a
hidden sign can be used before it is disclosed. A potential function shows that
sensitivity accumulated from many branches can be used only once.
\end{itemize}

\paragraph{Greedy independent sets.} The greedy MIS of a random order (also
known as the random greedy MIS) has been studied extensively. Its size on
random graphs goes back to Grimmett and McDiarmid~\cite{GrimmettM75}, and the
differential-equation method of Wormald~\cite{Wormald99} describes such greedy
processes on random graphs in great generality. Our analysis uses the basic
calculation behind these results---in a fixed order, a fresh vertex is accepted
with probability $\prod(1-pW)$ over the previously accepted vertices---but must
deal with an order chosen by an adversary who knows part of the randomness. On
arbitrary graphs, Blelloch, Fineman and Shun~\cite{BlellochFS12} and Fischer
and Noever~\cite{FischerN18} bounded the dependency depth of the random greedy
MIS, which governs parallel implementations; the query depth of the recursive
membership test is a different measure~\cite{Behnezhad21}, which is also
logarithmic with high probability~\cite{MitrovicS26}.

\paragraph{Information-theoretic tools.} We use Fisher
information~\cite{Fisher25} (see~\cite{PolyanskiyW25} for a modern treatment)
to bound how well an adaptive sequence of observations can tell the two
distributions apart. The decay of information along chains of noisy sign
observations is the phenomenon studied in broadcasting and reconstruction on
trees~\cite{KestenS66,EvansKPS00}. Abbe and Boix-Adser\`a~\cite{AbbeB20} and
Polyanskiy and Wu~\cite{PolyanskiyW19} developed information-percolation bounds
for recovering signs from noisy pairwise observations on general graphs, and
Mossel, Neeman and Sly~\cite{MosselNS15} showed that in sparse two-community
block models below the Kesten--Stigum threshold not even the parameters of the
model can be estimated. In our setting the observed pairs are chosen adaptively
by the algorithm, which can concentrate its queries on a few vertices. We
therefore do not use a reconstruction bound on a fixed graph, but instead
arrange the observations so that the posterior lives on a forest, where it can
be analyzed exactly by the sum-product recursion~\cite{Pearl88,KschischangFL01}.

Adaptive queries to noisy products of hidden signs have also been analyzed in
property testing. Yoshida~\cite{Yoshida11} proved a lower bound beyond the
birthday paradox for testing 2-XOR instances in the bounded-degree model, and
Chiplunkar, Kapralov, Khanna, Mousavifar and Peres~\cite{ChiplunkarKKMP18}
analyzed a problem in which an algorithm explores a random regular graph whose
edges carry either uniform labels or noisy products of hidden signs. In the
adjacency-matrix model, He~\cite{He26} recently proved an adaptive lower bound
for estimating the MAX-CUT value of dense graphs, by relating the distinguishing
power of each query to the prediction, from the previous answers, of whether its
endpoints lie in the same part of a hidden partition. In our setting even the
null distribution contains informative links, and many disclosures may draw on
the same hidden ancestor; the loads and the potential of \cref{sec:info} are
designed for this.

\subsection{Formal verification}\label{sec:formal}

All results of this paper---\cref{thm:main}, \cref{cor:mean-intro} and
\cref{prop:common}---have been formally verified in the Lean~4 proof
assistant~\cite{deMouraU21}, using the Mathlib library~\cite{Mathlib20}. The
formalization, of about $22{,}000$ lines, follows the proof presented here,
with the same construction, and it proves all statements of this paper with the
same constants. It states the query model
exactly as in \cref{sec:model}: algorithms are measurable families of decision
trees indexed by an arbitrary probability space of random coins, without any
bound on the number of queries, and the expected cost is an integral over the
coins. The development contains no unproved assertions and relies only on the
standard axioms of Lean (propositional extensionality, the axiom of choice,
and soundness of quotients). The remarks in \cref{sec:intro} on upper bounds,
on success probability one and on growing approximation factors are not part of
the formalization. The formalization is available at
\url{https://github.com/dj3500/sublinear-mis-lower-bound-lean}, and
\cref{app:lean} lists the Lean statements corresponding to the results of this
paper.

\subsection{Organization}

\Cref{sec:prelim} introduces the query model and the tools that we use from
prior work: concentration inequalities, the two-point method, Fisher
information, and elementary facts about random signs on trees.
\Cref{sec:construction} defines the two distributions, states the two main
propositions (separation and indistinguishability), and derives
\cref{thm:main} from them. \Cref{sec:caps,sec:hits,sec:scan} prove the
separation proposition: \cref{sec:caps} collects properties shared by all
independent sets, \cref{sec:hits} bounds how many vertices the queries can
touch, and \cref{sec:scan} analyzes the greedy scan in the chosen order.
\Cref{sec:oracle,sec:info} prove the indistinguishability proposition:
\cref{sec:oracle} introduces the enhanced oracle and its forest of hidden
signs, and \cref{sec:info} bounds the information. \Cref{sec:targets} treats
the mean and existential targets, and \cref{sec:conclusion} concludes with open
problems.

%=============================================================================
\section{Preliminaries}\label{sec:prelim}
%=============================================================================

\subsection{Conventions}

We write $[n]=\{1,\dots,n\}$, $\ln$ for the natural logarithm, and $\ind[E]$ for
the indicator of an event or condition $E$. A \emph{sign} is an element of
$\{+1,-1\}$, and we write $+$ and $-$ for $+1$ and $-1$. A graph $G$ on $[n]$ is
identified with its \emph{adjacency function}, which maps every unordered pair
$\{x,y\}$ of distinct vertices to $1$ if $x$ and $y$ are adjacent and to $0$
otherwise. An \emph{order} is a permutation $\pi$ of $[n]$; it lists the
vertices as $\pi(1),\pi(2),\dots,\pi(n)$. In \cref{sec:construction} and later
sections, $n$ is large and $L=\ln n$. Statements ``for all sufficiently large
$n$'' are uniform in all other parameters (such as the number of levels of the
construction and the algorithm) unless explicitly stated otherwise.

\subsection{The query model}\label{sec:model}

\begin{definition}[Decision trees]\label{def:tree}
Let $\mathcal Y$ be a set of possible outputs. A \emph{decision tree} $T$ with
outputs in $\mathcal Y$ is a finite rooted tree in which every internal node is
labeled with a query, i.e., an unordered pair of distinct vertices, and has two
children, one for each possible answer, and every leaf is labeled with an
element of $\mathcal Y$. To run $T$ on a graph $G$, start at the root; at an
internal node labeled $\{x,y\}$, move to the child corresponding to the answer
$G(\{x,y\})$; when a leaf is reached, output its label $T(G)$. The \emph{cost}
$\cost(T,G)$ is the number of internal nodes visited, and $\depth(T)$ is the
maximum cost over all root-to-leaf paths.
\end{definition}

\begin{definition}[Randomized algorithms]\label{def:randomized}
A \emph{randomized algorithm} consists of a probability space $(\Omega,\mu)$
and a family $(T_\omega)_{\omega\in\Omega}$ of decision trees such that, for every
graph $G$, the maps $\omega\mapsto\cost(T_\omega,G)$ and $\omega\mapsto T_\omega(G)$
are measurable. On input $G$ the algorithm
outputs the random variable $T_\omega(G)$, and its \emph{expected cost} on $G$ is
$\E_{\omega\sim\mu}[\cost(T_\omega,G)]$.
\end{definition}

The coins $\omega$ select the decision tree in advance; this captures adaptive
queries, arbitrary private randomness and unbounded computation. There is no
uniform bound on the depths of the trees $T_\omega$. For the ordered target the
output set is $\mathcal Y=\{\text{orders}\}\times\R$, and an output
$(\pi,\Mhat)$ \emph{succeeds} on $G$ if $\MG(\pi)\le\Mhat\le A\MG(\pi)$. A
decision tree with outputs in $\{0,1\}$ is called a \emph{test}. A query that
has already been asked can be answered from memory, so we may restrict
attention to trees without repetitions:

\begin{fact}\label{fact:norepeat}
For every decision tree $T$ there is a decision tree $T'$, no root-to-leaf path
of which repeats a query, such that $T'(G)=T(G)$ and $\cost(T',G)\le\cost(T,G)$
for every graph $G$, and $\depth(T')\le\depth(T)$.
\end{fact}

\subsection{Greedy sets}

For an order $\pi$, the \emph{greedy scan} of $\pi$ visits $\pi(1),\dots,\pi(n)$
in turn and \emph{accepts} a vertex if none of its neighbors was accepted
before. The accepted vertices form the \emph{greedy set} of $\pi$, of size
$\MG(\pi)$.

\begin{fact}\label{fact:greedy}
\begin{enumerate}[label=(\alph*)]
\item The greedy set of every order is an MIS, and every MIS $I$ is the greedy
set of every order that lists the members of $I$ first.
\item If every vertex of $G$ has degree at most $\Delta$, then every MIS has at
least $n/(\Delta+1)$ vertices, because every vertex is in the MIS or adjacent
to one of its members.
\end{enumerate}
\end{fact}

\subsection{Concentration inequalities}

We use two standard tail bounds, both based on exponential moments as
in~\cite{Chernoff52,Hoeffding63,Azuma67}.

\begin{lemma}[Chernoff bound]\label{lem:chernoff}
Let $X$ be a sum of independent indicator variables with $\E X\le\mu$. Then
$\Pr[X\ge2\mu]\le(e/4)^{\mu}$.
\end{lemma}

\begin{proof}
If $X=\sum_j\ind[E_j]$ with $\Pr[E_j]=p_j$, then $\E\,2^X=\prod_j(1+p_j)\le
e^{\sum_jp_j}\le e^\mu$, and by Markov's inequality
$\Pr[X\ge2\mu]=\Pr[2^X\ge4^\mu]\le e^\mu/4^\mu$.
\end{proof}

\begin{lemma}[Maximal Azuma--Hoeffding inequality]\label{lem:azuma}
Let $V_1,\dots,V_N$ be random variables adapted to a filtration
$\cF_0\subseteq\cF_1\subseteq\cdots\subseteq\cF_N$, such that
$\E[V_j\mid\cF_{j-1}]=0$ and $|V_j|\le b$ for all $j$. Then for every $w>0$,
\[
  \Pr\Bigl[\max_{m\le N}\Bigl|\sum_{j\le m}V_j\Bigr|\ge w\Bigr]
  \le 2N\exp\Bigl(-\frac{w^2}{2Nb^2}\Bigr).
\]
\end{lemma}

\begin{proof}
By convexity, $e^{\lambda x}$ lies below its chord on $[-b,b]$, so
$\E[e^{\lambda V_j}\mid\cF_{j-1}]\le\cosh(\lambda b)\le e^{\lambda^2b^2/2}$.
Iterating, $\E\,e^{\pm\lambda\sum_{j\le m}V_j}\le e^{m\lambda^2b^2/2}\le
e^{N\lambda^2b^2/2}$ for $m\le N$. Markov's inequality with $\lambda=w/(Nb^2)$
gives $\Pr[|\sum_{j\le m}V_j|\ge w]\le2e^{-w^2/(2Nb^2)}$ for each $m\ge1$, and a
union bound over $m\in\{1,\dots,N\}$ completes the proof (for $m=0$ the sum is
zero).
\end{proof}

\subsection{The two-point method}\label{sec:twopoint}

The following lemma packages Le Cam's two-point method~\cite{LeCam73,Yu97} in
the form we need. It is stated for a general \emph{target} $\tau(G,y)\ge0$,
depending on the graph and on the output $y=(\pi,\Mhat)$; the output succeeds
if $\tau(G,y)\le\Mhat\le A\,\tau(G,y)$. For the ordered target
$\tau(G,y)=\MG(\pi)$, and for the mean target $\tau(G,y)=\Mbar(G)$.

\begin{lemma}[Two-point lemma]\label{lem:twopoint}
Let $\cG$ be a class of graphs, $A\ge1$, $q\ge1$ an integer and $\kappa\in\R$.
Let $\cD_0,\cD_1$ be probability distributions over graphs, and let
$\eps,\eta\ge0$ be such that:
\begin{enumerate}[label=(\roman*)]
\item\label{it:tp-sep} for every decision tree $T$ with outputs in
$\{\text{orders}\}\times\R$ and $\depth(T)\le q$,
\[
  \Pr_{G\sim\cD_0}\bigl[G\in\cG\text{ and }A\,\tau(G,T(G))\le\kappa\bigr]\ge1-\eps,
  \qquad
  \Pr_{G\sim\cD_1}\bigl[G\in\cG\text{ and }\tau(G,T(G))>\kappa\bigr]\ge1-\eps;
\]
\item\label{it:tp-ind} for every test $T$ with $\depth(T)\le q$,
$\bigl|\Pr_{\cD_1}[T(G)=1]-\Pr_{\cD_0}[T(G)=1]\bigr|\le\eta$.
\end{enumerate}
Let $0<\delta\le1/2$ satisfy $\eta+4\eps<\delta$. Then every randomized algorithm
that succeeds with probability at least $1/2+\delta$ on every $G\in\cG$ has expected
cost greater than $\delta q/2$ on some $G\in\cG$.
\end{lemma}

\begin{proof}
Suppose, to the contrary, that the expected cost is at most $\delta q/2$ on every
$G\in\cG$. Replace each tree $T_\omega$ by its truncation $T'_\omega$ at depth $q$:
every node at depth $q$ that is not a leaf becomes a leaf with an arbitrary fixed
output. Then $T'_\omega(G)=T_\omega(G)$ whenever $\cost(T_\omega,G)\le q$, and by
Markov's inequality $\Pr_\omega[\cost(T_\omega,G)>q]\le\delta/2$. Hence the
truncated algorithm succeeds with probability at least $\psi:=1/2+\delta/2$ on every
$G\in\cG$.

Fix $\omega$ and write $T=T'_\omega$ and $T(G)=(\pi,\Mhat)$. Let $S_\omega(G)$ be the
event that $G\in\cG$ and the output succeeds, and let $E_\omega(G)$ be the event
$\Mhat>\kappa$. On the event in~\ref{it:tp-sep} for $\cD_0$, success implies
$\Mhat\le A\tau\le\kappa$, so $E_\omega$ fails; on the event in~\ref{it:tp-sep}
for $\cD_1$, success implies $\Mhat\ge\tau>\kappa$, so $E_\omega$ holds. Therefore
\[
  \Pr_{\cD_0}[S_\omega]\le1-\Pr_{\cD_0}[E_\omega]+\eps,\qquad
  \Pr_{\cD_1}[S_\omega]\le\Pr_{\cD_1}[E_\omega]+\eps .
\]
The event $E_\omega$ is decided by a test of depth at most $q$ (replace each leaf
label $(\pi,\Mhat)$ by $\ind[\Mhat>\kappa]$), so by~\ref{it:tp-ind},
$\Pr_{\cD_0}[S_\omega]+\Pr_{\cD_1}[S_\omega]\le1+2\eps+\eta$ for every $\omega$.
Averaging over $\omega$ and exchanging the order of the two expectations,
\[
  1+2\eps+\eta\ \ge\ \sum_{b\in\{0,1\}}\E_{G\sim\cD_b}\bigl[\Pr_\omega[S_\omega(G)]\bigr]
  \ \ge\ 2\psi(1-\eps)\ \ge\ 2\psi-2\eps = 1+\delta-2\eps,
\]
where we used that $\Pr_\omega[S_\omega(G)]\ge\psi$ when $G\in\cG$, that
$\Pr_{\cD_b}[G\in\cG]\ge1-\eps$ by~\ref{it:tp-sep}, and that $\psi\le1$. This gives
$\delta\le\eta+4\eps$, a contradiction.
\end{proof}

\subsection{Fisher information}\label{sec:fisher}

Let $\cO$ be a finite set and let $(P_h)_{h\in J}$ be a family of probability
distributions on $\cO$, indexed by an interval $J\subseteq\R$, such that the
support $\{o:P_h(o)>0\}$ does not depend on $h$ and every $P_h(o)$ is
differentiable in $h$. The \emph{score} of an outcome $o$ in the support is
$\partial_h\ln P_h(o)$, and the \emph{Fisher information}~\cite{Fisher25} is its
mean square,
\[
  \cI(h)=\sum_{o}P_h(o)\bigl(\partial_h\ln P_h(o)\bigr)^2 .
\]
We need two standard facts, \cref{lem:fisher-test,lem:chain}; see,
e.g.,~\cite{PolyanskiyW25} for background.

\begin{lemma}\label{lem:fisher-test}
\begin{enumerate}[label=(\alph*)]
\item The score has mean zero: $\sum_oP_h(o)\,\partial_h\ln P_h(o)=0$.
\item For every event $E\subseteq\cO$, $|\partial_hP_h(E)|\le\frac12\sqrt{\cI(h)}$.
Consequently, if $[0,H]\subseteq J$, then
$|P_H(E)-P_0(E)|\le\frac{H}{2}\sup_{0\le h\le H}\sqrt{\cI(h)}$.
\item Let $(P^{(l)}_h)_h$, for $l$ in a finite index set, be families as above (on
possibly different finite sets), with Fisher informations $\cI^{(l)}$, let $E_l$
be an event for each $l$, and let $w_l\ge0$ be weights with $\sum_lw_l=1$ that do
not depend on $h$. Then
\[
  \Bigl|\sum_lw_l\bigl(P^{(l)}_H(E_l)-P^{(l)}_0(E_l)\bigr)\Bigr|
  \le\frac H2\sup_{0\le h\le H}\Bigl(\sum_lw_l\,\cI^{(l)}(h)\Bigr)^{1/2}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\sigma_h(o)=\partial_h\ln P_h(o)$. Part~(a) follows by differentiating
$\sum_oP_h(o)=1$. For~(b), by~(a) and the Cauchy--Schwarz inequality,
\[
  |\partial_hP_h(E)|=\bigl|\E_h[\ind_E\,\sigma_h]\bigr|
  =\bigl|\E_h[(\ind_E-P_h(E))\,\sigma_h]\bigr|
  \le\sqrt{P_h(E)(1-P_h(E))}\,\sqrt{\cI(h)}\le\tfrac12\sqrt{\cI(h)},
\]
and integrating over $[0,H]$ gives the second claim. For~(c), bound the
derivative of $\sum_lw_lP^{(l)}_h(E_l)$ by $\frac12\sum_lw_l\sqrt{\cI^{(l)}(h)}$
using~(b), and use $\sum_lw_l\sqrt{x_l}\le(\sum_lw_lx_l)^{1/2}$.
\end{proof}

The second fact is the \emph{chain rule} (see also~\cite{Zamir98}): Fisher
information adds up over an adaptively chosen sequence of observations. Consider an experiment that
produces a sequence $o=(y_1,\dots,y_N)$ of binary observations, of bounded
length, as follows. A fixed rule, which does not depend on $h$, decides after
each prefix $(y_1,\dots,y_{j-1})$ whether to stop and, if not, which observation
to make next; the $j$-th observation then has a conditional distribution
$P_h(y_j\mid y_1,\dots,y_{j-1})$, differentiable in $h$ with support independent
of $h$. Let $\sigma_j=\partial_h\ln P_h(y_j\mid y_1,\dots,y_{j-1})$ be the
\emph{conditional score} of the $j$-th observation.

\begin{lemma}[Chain rule]\label{lem:chain}
In this setting, the score of the outcome is $\sum_j\sigma_j$, and
\[
  \cI(h)=\E_h\Bigl[\sum_j\sigma_j^2\Bigr]
  =\E_h\Bigl[\sum_j\E_h\bigl[\sigma_j^2\mid y_1,\dots,y_{j-1}\bigr]\Bigr].
\]
\end{lemma}

\begin{proof}
The probability of an outcome is the product of its conditional probabilities,
so its score is $\sum_j\sigma_j$. By \cref{lem:fisher-test}(a) applied to the
conditional distribution, $\E_h[\sigma_j\mid y_1,\dots,y_{j-1}]=0$; hence the cross
terms $\E_h[\sigma_i\sigma_j]$, $i<j$, vanish.
\end{proof}

\subsection{Random signs on trees}\label{sec:signs}

A random sign $\xi$ has \emph{field} $w\in\R$ if
$\Pr[\xi=\sigma]=e^{\sigma w}/(e^w+e^{-w})$ for $\sigma=\pm1$; equivalently,
$w=\frac12\ln(\Pr[\xi=+]/\Pr[\xi=-])$. Then $\E\xi=\tanh w$. We write
$\artanh x=\frac12\ln\frac{1+x}{1-x}$ for $|x|<1$, so that a sign with mean $m$
has field $\artanh m$.

A \emph{link} of strength $\beta\in(-1,1)$ between two signs $\sigma$ and $\xi$
is a factor $1+\beta\sigma\xi$ in a probability distribution. Since
\begin{equation}\label{eq:link-exp}
  1+\beta\sigma\xi=\sqrt{1-\beta^2}\,\exp\bigl(\sigma\xi\artanh\beta\bigr)
  \qquad(\sigma,\xi\in\{\pm1\}),
\end{equation}
a link shifts fields: if, apart from the link, $\xi$ has field $w$, then
conditional on $\sigma$ it has field $w+\sigma\artanh\beta$. Conversely, summing
$\xi$ out,
\begin{equation}\label{eq:message}
  \sum_{\xi=\pm1}e^{w\xi}(1+\beta\sigma\xi)=(e^w+e^{-w})\bigl(1+\beta\sigma\tanh w\bigr),
\end{equation}
so a link transmits to $\sigma$ an effective link of strength $\beta\tanh w$. In
a tree-structured model (a product of links over the edges of a tree, possibly
with some signs fixed), applying~\eqref{eq:message} from the leaves upward
computes all marginals; this is the sum-product (belief propagation)
algorithm~\cite{Pearl88,KschischangFL01}.

The following example explains a weighting that will appear in
\cref{sec:info}. Let $\xi_0,\xi_1,\dots,\xi_j$ be signs with distribution
proportional to $\prod_{i=1}^j(1+\beta_i\xi_{i-1}\xi_i)$. Under this distribution
$\xi_0$ and the $j$ products $\xi_{i-1}\xi_i$ are independent signs, with means $0$
and $\beta_1,\dots,\beta_j$, so $\E[\xi_0\xi_j]=\beta_1\beta_2\cdots\beta_j$: the
correlation decays geometrically along the chain. Now let
$\beta_1=\dots=\beta_{j-1}=\beta$ be fixed, and let the last strength $\beta_j=h$ be a
parameter. Observing $\xi_0$ alone gives no information about $h$, since $\xi_0$ is
a uniform sign whatever $h$ is. Given $\xi_0$, the sign $\xi_j$ equals $\pm1$ with
probabilities $(1\pm u)/2$, where $u=\beta^{j-1}h\,\xi_0$ is its conditional mean.
So the score of the observation $\xi_j=y$ is $y\,\partial_hu/(1+yu)$, and its
Fisher information is $(\partial_hu)^2/(1-u^2)=\beta^{2(j-1)}/(1-u^2)\approx\beta^{2(j-1)}$.
What matters is thus the \emph{squared} correlation
$\beta^{2(j-1)}=\E[\xi_0\xi_{j-1}]^2$ between $\xi_0$ and the near end $\xi_{j-1}$
of the $h$-dependent link, as in the theory of broadcasting on
trees~\cite{KestenS66,EvansKPS00}; the correlation $\E[\xi_0\xi_j]=\beta^{j-1}h$
itself vanishes at $h=0$. The range $[0,H]$ of the parameter enters only when
the information is converted into a bound on the difference of probabilities,
through the factor $H$ in \cref{lem:fisher-test}(b).

We will also use the following elementary inequalities.

\begin{fact}\label{fact:calc}
\begin{enumerate}[label=(\alph*)]
\item If $|x|\le1/2$, then $|\artanh x|\le2|x|$ and $\frac{d}{dx}\artanh x=\frac1{1-x^2}\le2$.
\item The functions $\tanh$ and $\sech^2=1-\tanh^2$ are $1$-Lipschitz, and the
function $w\mapsto e^w/(e^w+e^{-w})$ is $\frac12$-Lipschitz.
\item If $0\le q\le1/2$, then $\ln(1-q)\ge-2q$; hence $(1-q)^m\ge e^{-2qm}$.
\item If $1/2\le y\le x\le1$, then $x-y\le\ln(x/y)\le2(x-y)$.
\item If $0\le x\le1$, then $e^x-1\le2x$.
\end{enumerate}
\end{fact}

\subsection{Pseudo-edges}\label{sec:pseudo}

Our distributions are \emph{stochastic block models}~\cite{HollandLL83}: each
vertex has a hidden type, and given the types the pairs are adjacent
independently, with probability depending on the two types. In the
adjacency-matrix model a non-edge can carry information about the types: if
pairs of some types are more likely to be adjacent than others, a non-edge makes
those types slightly less likely. With nearly $n^{4/3}$ queries, almost all of
which are answered by non-edges, such small effects could add up.

Azarmehr, Behnezhad, Roghani and Rubinstein~\cite{AzarmehrBRR25} neutralize them
by generating the graph in two stages, which they call \emph{pseudo-edges} and
real edges. We use this idea in the following form. If every pair is adjacent
with probability $p\,W$, where $p$ is the same for all pairs and $W\in[0,1]$
depends on the types, then we may first mark each pair as a \emph{hit} with
probability $p$, independently of everything else, and then turn each hit into
an edge with probability $W$. A pair that is not a hit is a non-edge whatever
the types are. Hence an answer ``non-edge'' to a query that is not a hit reveals
nothing about the types, and we may even reveal to the algorithm which queried
pairs are hits. Only the few hits need to be analyzed.

%=============================================================================
\section{The two distributions}\label{sec:construction}
%=============================================================================

\subsection{Parameters}\label{sec:params}

Let $n$ be large, $L=\ln n$, and fix an integer $k$ with
\begin{equation}\label{eq:k-range}
  2\le k\le\sqrt{L/\ln L}.
\end{equation}
All asymptotic statements below are uniform over this range of $k$. We use the
parameters in \cref{tab:params}.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}
\toprule
symbol & value & role\\
\midrule
$d$ & $n^{1/3}$ & degree scale \\
$p$ & $d^{-2}=n^{-2/3}$ & probability that a pair is a hit \\
$s$ & $n^{-1/(6k)}$ & ratio of consecutive level sizes \\
$z_i$ & $s^i$ for $1\le i\le k$, and $z_0=1-\sum_{i=1}^kz_i$ & fraction of vertices at level $i$\\
$c_i$ & $L^{-2}$ for $0\le i<k$, and $c_k=L^{-6}$ & same-sign factor within level $i$\\
$a$ & $L^{-4}$ & factor between consecutive levels\\
$\theta$ & $L^{10}s$ & bias below the top pair of levels\\
$H$ & $L^{10}s^k$ & top bias under the alternative\\
\bottomrule
\end{tabular}
\caption{Parameters of the construction.}
\label{tab:params}
\end{table}

We will use the following identities and estimates repeatedly.
\begin{enumerate}[label=(P\arabic*)]
\item\label{P1} $np=d$, $np^2=1/d$, and $s^k=n^{-1/6}=d^{-1/2}$. Hence $z_k=d^{-1/2}$,
$dz_k^2=1$, $\sqrt d\,z_k=1$ and $s^{4k}=p$.
\item\label{P2} $\ln(1/s)=L/(6k)\ge\sqrt{L\ln L}/6$ by~\eqref{eq:k-range}. Hence for
every fixed $m$ we have $s\le L^{-m}$ as soon as $\sqrt{L/\ln L}\ge6m$. In particular,
for large $n$: $s\le L^{-14}$, so $\theta\le L^{-4}$, $2\theta\le1/L$, $H\le\theta$, and
$z_0\ge3/4$.
\end{enumerate}
The number $s$ is thus smaller than any fixed power of $1/L$; for the choice
$k=\lfloor\sqrt{L/\ln L}\rfloor$ that optimizes \cref{thm:main}, it is
$n^{-o(1)}$.

\subsection{Types, kernel and the two distributions}

\begin{definition}[Types]\label{def:types}
A \emph{type} is a pair $(i,u)$ of a level $i\in\{0,\dots,k\}$ and a sign
$u\in\{+,-\}$. The \emph{type distribution} $\mu$ gives type $(0,+)$ probability
$z_0$, type $(0,-)$ probability $0$, and each of $(i,+)$ and $(i,-)$ probability
$z_i/2$ for $i\ge1$. In other words, a vertex has level $i$ with probability
$z_i$; level-$0$ vertices have sign $+$, and other vertices have a uniformly random
sign.
\end{definition}

\begin{definition}[Kernel]\label{def:kernel}
For $h\in[0,H]$ let $\gamma_i=\theta$ for $1\le i<k$ and $\gamma_k=h$. For types
$\tau=(i,u)$ and $\nu=(j,v)$ let
\begin{equation}\label{eq:kernel}
  W_{\tau\nu}=
  \begin{cases}
    c_i & \text{if } i=j \text{ and } u=v,\\
    1 & \text{if } i=j \text{ and } u\ne v,\\
    a\,(1-\gamma_{\max(i,j)}\,uv) & \text{if } |i-j|=1,\\
    0 & \text{if } |i-j|\ge2.
  \end{cases}
\end{equation}
\end{definition}

All values of $W$ lie in $[0,1]$. Pairs at levels $0$ and $1$ have
$W=a(1-\theta v)$, where $v$ is the sign of the level-$1$ endpoint: level-$1$
vertices of sign $+$ have fewer neighbors at level $0$. The kernel depends on
$h$ only through pairs at levels $k-1$ and $k$.

\begin{definition}[The distributions $\cD_h$]\label{def:Dh}
For $h\in[0,H]$, a \emph{world} consists of:
\begin{itemize}
\item a type $\tau(x)$ for every vertex $x$, drawn independently from $\mu$;
\item a \emph{hit bit} $\mathsf H_e\in\{0,1\}$ for every pair $e$, equal to $1$ with
probability $p$, independently of each other and of the types;
\item a \emph{retention bit} $\mathsf R_e\in\{0,1\}$ for every pair $e=\{x,y\}$, equal to
$1$ with probability $W_{\tau(x)\tau(y)}$, independently for all pairs given the
types.
\end{itemize}
The graph of the world has edge set $\{e:\mathsf H_e\mathsf R_e=1\}$, and $\cD_h$ is the
distribution of this graph. A pair $e$ with $\mathsf H_e=1$ is called a \emph{hit}. We
call $\cD_0$ the \emph{null distribution} and $\cD_H$ the \emph{alternative}. We
write $\Pr_h$ and $\E_h$ for probabilities and expectations over the world with
parameter $h$.
\end{definition}

Given the types, each pair is an edge with probability $pW_{\tau\nu}$,
independently, so $\cD_h$ is a stochastic block model; the hit bits implement the
pseudo-edges of \cref{sec:pseudo}. The \emph{levels} of the vertices, being part
of the types, have the same distribution under every $\cD_h$, and so do the hit
bits. Note that even under $\cD_0$ there are edges between levels $k-1$ and $k$;
only their dependence on the signs disappears.

\subsection{Reading the scales}\label{sec:scales}

The following heuristics explain the choice of parameters; they are not used in
the proofs. It is convenient to measure numbers of accepted vertices in units of
$1/p$: a set of $x/p$ accepted vertices of one sign at level $i$ blocks a
fraction $1-(1-p)^{x/p}\approx1-e^{-x}$ of the later candidates of the opposite
sign at that level. We write $\MG(\pi)$ in these units as $p\,\MG(\pi)$.

\begin{itemize}
\item \emph{Independent sets are small.} An independent set contains at most
about $6L/(pc_i)$ vertices of each type at level $i$, because a larger set of
vertices of one type contains an edge with overwhelming probability; and it
cannot contain more than $10L/p$ vertices of each of the two signs of a level,
because two such sets would be joined by an edge (\cref{lem:caps}). In particular
$p\,|I|=O(kL^3+L^7)$ for every independent set $I$.
\item \emph{Time scales.} In the first $t$ positions of an order, about $tz_i$
vertices of level $i$ appear. Acceptances at level $i$ start to block each other
at about $U_i\approx1/(pz_i)$ positions. Since $z_{i+1}=sz_i$, level $i+1$
becomes active a factor $1/s$ later than level $i$.
\item \emph{Gain per level.} Once level $i-1$ has a lead of order $1/p$ for one
sign, a fresh level-$i$ vertex of the favored sign is more likely, by a relative
amount of order $a\gamma_i$, to avoid the accepted vertices of level $i-1$. For
$i<k$ this is $a\theta=L^6s$. By time $T_i\approx a/(pz_{i+1})=1/(pz_iL^4s)$,
still far before level $i+1$ becomes active, this advantage has produced about
$pT_iz_i\cdot a\theta\approx L^2$ (in units of $1/p$) more acceptances of the
favored sign---far more than the $10L$ that suffice to shut the other sign out.
\item \emph{The top level.} Over the whole scan, the gain at the top level is
$pnz_k\cdot aH=dz_k\cdot L^6z_k=L^6$ under $\cD_H$, by~\ref{P1}. Under $\cD_0$
there is no bias at the top level, and its two signs together contribute only
$O(L)$.
\item \emph{The powers of $L$.} They leave room between these scales. With
$c_i=L^{-2}$, the levels below the top contribute only $O(kL^3)$ to
$p\,\MG(\pi)$; with $a=L^{-4}$, the accepted vertices of a level then block only a
fraction $O(aL^3)=O(1/L)$ of the candidates at the neighboring levels; and
$\theta=L^{10}s$ makes the gain per level $L^2$. At the top level,
$c_k=L^{-6}$ allows one sign to accumulate $L^5$ acceptances (in units of
$1/p$) without blocking itself, as $c_kL^5=1/L$, and $H=L^{10}s^k$ makes the gain
$L^6$; the resulting $L^5$ exceeds the contribution $O(kL^3)$ of the lower
levels by a factor larger than any constant $A$. The quantities $\rho=L\theta$
and $\omega=L^2\theta$ of \cref{sec:oracle,sec:info} insert further factors of
$L$ for the information bound.
\end{itemize}

\subsection{The query budget and the two main propositions}

The query budget is
\begin{equation}\label{eq:budget}
  q=\bigl\lfloor n^{4/3-1/(2k)}L^{-24k}\bigr\rfloor=\bigl\lfloor p^{-2}s^3L^{-24k}\bigr\rfloor .
\end{equation}
In $q$ queries, the expected number of hits is at most $pq$. We set $r=p^2q$,
which is $pq$ in units of $1/p$, and record that
\begin{equation}\label{eq:r}
  r=p^2q\le s^3L^{-24k}\le1,
  \qquad
  pq\,z_i\ge pq\,z_k\ge\tfrac12e^{L/8}\quad\text{for all }i,
\end{equation}
for large $n$. The second bound holds because $pqz_k\ge\frac12p^{-1}s^{k+3}L^{-24k}
=\frac12n^{1/2-1/(2k)}L^{-24k}\ge\frac12n^{1/4}e^{-24\sqrt{L\ln L}}$.

\begin{proposition}[Separation]\label{prop:separation}
For all sufficiently large $n$, every $k$ in the range~\eqref{eq:k-range}, and
every decision tree $T$ of depth at most $q$ whose leaves are labeled with orders,
writing $\pi=T(G)$ for the order output on $G$:
\begin{align*}
  \Pr_{G\sim\cD_0}\bigl[G\in\cG_n\text{ and }p\,\MG(\pi)\le77kL^3\bigr]&\ge1-4n^{-16},\\
  \Pr_{G\sim\cD_H}\bigl[G\in\cG_n\text{ and }p\,\MG(\pi)\ge L^5\bigr]&\ge1-4n^{-16}.
\end{align*}
\end{proposition}

\begin{proposition}[Indistinguishability]\label{prop:indist}
For all sufficiently large $n$, every $k$ in the range~\eqref{eq:k-range}, and
every test $T$ of depth at most $q$,
\[
  \bigl|\Pr_{G\sim\cD_H}[T(G)=1]-\Pr_{G\sim\cD_0}[T(G)=1]\bigr|\le\frac{100}{L}.
\]
\end{proposition}

\Cref{prop:separation} is proved in \cref{sec:scan} (using
\cref{sec:caps,sec:hits}), and \cref{prop:indist} in \cref{sec:info} (using
\cref{sec:oracle}).

\subsection{Proof of the main theorem}\label{sec:main-proof}

\begin{proof}[Proof of \cref{thm:main} from \cref{prop:separation,prop:indist}]
Let $n$ be large and $k$ in the range~\eqref{eq:k-range}. We apply
\cref{lem:twopoint} with $\cG=\cG_n$, $\cD_0$ and $\cD_1=\cD_H$, the ordered
target $\tau(G,(\pi,\Mhat))=\MG(\pi)$, the budget $q$ of~\eqref{eq:budget},
$\kappa=L^4/p$, $\eps=4n^{-16}$ and $\eta=100/L$. Condition~\ref{it:tp-sep} holds by
\cref{prop:separation}: under $\cD_0$ we have $A\,\MG(\pi)\le77AkL^3/p\le\kappa$,
since $77Ak\le77A\sqrt L\le L$ for large $n$, and under $\cD_H$ we have
$\MG(\pi)\ge L^5/p>\kappa$. Condition~\ref{it:tp-ind} holds by
\cref{prop:indist}, and $\eta+4\eps<\delta$ for large $n$. Hence every algorithm
as in the theorem has expected cost greater than $\delta q/2$ on some $G\in\cG_n$.
Writing $R=n^{4/3-1/(2k)}L^{-24k}$, we have $R\ge2$ for large $n$, so
$q=\lfloor R\rfloor\ge R/2$, and the expected cost exceeds $\delta R/4$. This
proves the second statement of the theorem.

For the first statement, let $u=\sqrt{L/\ln L}$ and $k=\lfloor u\rfloor$, so that
$2\le k\le u<k+1\le2k$ for large $n$. Then $L/(2k)\le L/u=\sqrt{L\ln L}$ and
$24k\ln L\le24u\ln L=24\sqrt{L\ln L}$, and therefore
\[
  R=n^{4/3}\exp\Bigl(-\frac{L}{2k}-24k\ln L\Bigr)\ge n^{4/3}\exp\bigl(-25\sqrt{L\ln L}\bigr).
  \qedhere
\]
\end{proof}

%=============================================================================
\section{Independent sets in the block model}\label{sec:caps}
%=============================================================================

For a set $I$ of vertices and a type $(i,u)$, let $X_{i,u}(I)$ be the number of
vertices of type $(i,u)$ in $I$. The following lemma shows that independent sets
are small in a strong, uniform sense.

\begin{lemma}[Caps on independent sets]\label{lem:caps}
Let $h\in[0,H]$. For all sufficiently large $n$, with probability at least
$1-3n^{-17}$ over the world, every independent set $I$ of $G$ satisfies, for every
level $i$,
\begin{align}
  p\,\bigl(X_{i,+}(I)+X_{i,-}(I)\bigr)&\le12L/c_i, \label{eq:cap-mass}\\
  p\,\min\bigl(X_{i,+}(I),X_{i,-}(I)\bigr)&\le10L. \label{eq:cap-min}
\end{align}
\end{lemma}

The second inequality says that once one sign of a level has more than $10L/p$
members in an independent set, the other sign has at most $10L/p$ members.

\begin{proof}
Condition on the types. Fix a type $(i,u)$ and let $m=\lceil6L/(pc_i)\rceil$. For a
fixed set $S$ of $m$ vertices of type $(i,u)$, the $\binom m2$ pairs inside $S$ are
non-edges independently, each with probability $1-pc_i$. By a union bound over at
most $n^m$ such sets, the probability that some independent set contains $m$
vertices of type $(i,u)$ is at most
\[
  n^m(1-pc_i)^{\binom m2}\le\exp\Bigl(mL-\frac{pc_i\,m(m-1)}{2}\Bigr)\le
  \exp\Bigl(mL-\frac{m(6L-1)}{2}\Bigr)\le e^{-mL}\le e^{-18L},
\]
using $pc_i(m-1)\ge6L-pc_i\ge6L-1$ and $m\ge18$. Similarly, let $m=\lceil10L/p\rceil$.
For fixed sets $S$ and $S'$ of $m$ vertices of types $(i,+)$ and $(i,-)$, the $m^2$
pairs between them are non-edges independently with probability $1-p$ each. So
the probability that some independent set contains $m$ vertices of each sign at
level $i$ is at most $n^{2m}(1-p)^{m^2}\le e^{2mL-pm^2}\le e^{-8mL}\le e^{-18L}$.
There are at most $2(k+1)$ types and $k+1$ levels, so all these events fail with
probability at most $3(k+1)e^{-18L}\le3n^{-17}$. If none of them occurs, every
independent set has fewer than $6L/(pc_i)$ vertices of each type at level $i$,
which gives~\eqref{eq:cap-mass}, and fewer than $10L/p$ vertices of one of the two
signs, which gives~\eqref{eq:cap-min}.
\end{proof}

\begin{lemma}[Degrees]\label{lem:degrees}
Let $h\in[0,H]$. With probability at least $1-n(e/4)^d$, every vertex of $G$ has
degree at most $2d=2n^{1/3}$.
\end{lemma}

\begin{proof}
The degree of a vertex is at most the number of hits incident to it, which is a
sum of $n-1$ independent indicators of mean $p$, with total mean at most $np=d$.
Apply \cref{lem:chernoff} and a union bound over the vertices.
\end{proof}

\begin{corollary}[The promise]\label{cor:promise}
For all sufficiently large $n$, every $k$ in the range~\eqref{eq:k-range} and
every $h\in[0,H]$, if the conclusions of \cref{lem:caps,lem:degrees} hold then
$G\in\cG_n$. In particular $\Pr_h[G\notin\cG_n]\le3n^{-17}+n(e/4)^d\le n^{-16}$.
\end{corollary}

\begin{proof}
The degree condition is \cref{lem:degrees}, and the lower bound
in~\eqref{eq:promise} follows from \cref{fact:greedy}(b). For an MIS $I$,
summing~\eqref{eq:cap-mass} over the levels gives
$p|I|\le\sum_i12L/c_i=12(kL^3+L^7)\le24L^7$, since $k\le L^4$; that is,
$|I|\le24n^{2/3}L^7$.
\end{proof}

%=============================================================================
\section{How many vertices can the queries touch?}\label{sec:hits}
%=============================================================================

In this section we fix $h\in[0,H]$ and a decision tree $T$ of depth at most $q$ in
which no path repeats a query (\cref{fact:norepeat}); its outputs are irrelevant.
We run $T$ on the graph of a random world, and let $e_1,e_2,\dots,e_Q$ ($Q\le q$)
be the queries it asks. A query is a \emph{hit} if its hit bit is $1$. A vertex is
\emph{touched} after $m$ steps if it is an endpoint of a hit among
$e_1,\dots,e_m$. We write $K$ for the number of hits, and $N_i$ for the number of
vertices at level $i$ touched at the end. A hit $e_m=\{x,y\}$ is \emph{old--old}
if both $x$ and $y$ were touched after $m-1$ steps; for levels $i$ and $j$, let
$O_{ij}$ be the number of old--old hits with one endpoint at level $i$ and the
other at level $j$.

\begin{definition}[Exposure]\label{def:exposure}
The \emph{exposure} $\cE_m$ after $m$ steps consists of the queries
$e_1,\dots,e_m$, their hit bits, the retention bits of those of them that are
hits, and the types of the vertices touched after $m$ steps.
\end{definition}

The answers of $T$ to its first $m$ queries are determined by $\cE_m$ (the answer
to $e_j$ is $\mathsf H_{e_j}\mathsf R_{e_j}$, which is $0$ for a non-hit), and hence so
is the next query $e_{m+1}$. Moreover, if a world agrees with a given exposure on
the coordinates that the exposure lists, then running $T$ on it produces that same
exposure. Thus the event that the exposure takes a given value is the event that
finitely many coordinates of the world take given values. Since the world is
drawn from a product distribution (types independent, hit bits independent,
retention bits conditionally independent given the types of their endpoints), we
obtain the following principle of deferred decisions.

\begin{lemma}[Deferred decisions]\label{lem:deferred}
Conditional on $\cE_m$: the types of the untouched vertices are independent with
distribution $\mu$; the hit bits of the pairs other than $e_1,\dots,e_m$ are
independent Bernoulli($p$) variables, independent of the types; and,
conditional moreover on all types, the retention bits of the pairs other than
the hits among $e_1,\dots,e_m$ are independent of each other and of the hit bits,
the retention bit of a pair with endpoint types $\tau,\nu$ being $1$ with
probability $W_{\tau\nu}$.
\end{lemma}

The same principle applies to any larger collection of exposed coordinates
that has the same structure, in particular to the histories used in
\cref{sec:scan}.

\begin{lemma}[Hits and touched vertices]\label{lem:hits}
For every $h\in[0,H]$ and every decision tree $T$ of depth at most $q$ without
repeated queries:
\begin{enumerate}[label=(\alph*)]
\item $\E\,2^K\le e^{pq}$ and $\E\,2^{N_i}\le e^{3pqz_i}$ for every level $i$. Hence
$\Pr[K>2pq]\le e^{-(2\ln2-1)pq}$ and $\Pr[N_i>10pqz_i]\le e^{-(10\ln2-3)pqz_i}$.
\item $\E N_i\le2pqz_i$. If $pqz_i\ge1$ and $pqz_j\ge1$, then
$\E[N_iN_j]\le8(pqz_i)(pqz_j)$.
\item $\E\,O_{ij}\le p\,\E[N_iN_j]$ for all levels $i,j$.
\end{enumerate}
\end{lemma}

Intuitively, adaptivity does not help $T$ to find hits, or to touch many vertices
of a particular level. Whatever $T$ does, each new query is a hit with
probability $p$, independently of the past, and each newly touched vertex has a
fresh type with distribution $\mu$ (\cref{lem:deferred}). Thus $K$ is
stochastically dominated by a binomial random variable with parameters $q$ and
$p$, and the types of the at most $2K$ touched vertices behave like independent
samples from $\mu$, a fraction of about $z_i$ of which lie at level $i$. An
old--old hit, finally, requires a query between two vertices that are already
touched, and such a query is a hit with probability $p$. The proof makes these
heuristics precise by computing moments one query at a time.

\begin{proof}
Let $K_m$ and $N_{i,m}$ be the values after $m$ steps ($K_m=K_Q$ and $N_{i,m}=N_{i,Q}$
for $m\ge Q$). By \cref{lem:deferred}, conditional on $\cE_m$ the next query
$e_{m+1}$ (if any) is fixed and has not been asked before, its hit bit is $1$ with
probability $p$, and its untouched endpoints have independent types with
distribution $\mu$, independent of the hit bit. Let $D_{m+1}\in\{0,1,2\}$ be the
number of untouched endpoints of $e_{m+1}$ at level $i$; then
$N_{i,m+1}=N_{i,m}+\mathsf H_{e_{m+1}}D_{m+1}$.

(a) We have $\E[2^{K_{m+1}}\mid\cE_m]\le2^{K_m}(1+p)\le2^{K_m}e^{p}$. Since each of at
most two endpoints is at level $i$ with probability $z_i$,
$\E[2^{\mathsf H D}\mid\cE_m]\le1-p+p(1+z_i)^2\le1+3pz_i\le e^{3pz_i}$. Iterating over
the at most $q$ steps gives the bounds on $\E2^K$ and $\E2^{N_i}$, and Markov's
inequality gives $\Pr[K\ge2pq]\le e^{pq}4^{-pq}$ and
$\Pr[N_i\ge10pqz_i]\le e^{3pqz_i}2^{-10pqz_i}$.

(b) Since $\E[\mathsf HD\mid\cE_m]\le2pz_i$, we get $\E N_i\le2pqz_i$. For the
second moment, $\mathsf HD\le2$ gives
$N_{i,m+1}^2\le N_{i,m}^2+2N_{i,m}\mathsf HD+2\mathsf HD$, and hence
$\E N_{i,m+1}^2\le\E N_{i,m}^2+4pz_i\,\E N_{i,m}+4pz_i\le\E N_{i,m}^2+8p^2z_i^2m+4pz_i$.
Summing over $m<q$ yields $\E N_i^2\le(2pqz_i)^2+4pqz_i\le8(pqz_i)^2$ when
$pqz_i\ge1$. The Cauchy--Schwarz inequality now gives the bound on $\E[N_iN_j]$.

(c) Whether $e_{m+1}$ joins two touched vertices at levels $i$ and $j$ is determined
by $\cE_m$, and given $\cE_m$ its hit bit is $1$ with probability $p$. Hence
$\E\,O_{ij}=p\,\E[J]$, where $J$ is the number of queries that, when asked, join
two touched vertices at levels $i$ and $j$. These queries are distinct pairs, each
consisting of a touched vertex at level $i$ and a touched vertex at level $j$ at
the end, so $J\le N_iN_j$.
\end{proof}

We stress that in~(c) we condition on the exposure \emph{before} the hit bit of
the query is drawn; conditioning on the final touched sets instead would bias the
hit bits.

\begin{corollary}\label{cor:hits}
For all sufficiently large $n$, uniformly over $k$ in the
range~\eqref{eq:k-range}, $h\in[0,H]$, and trees $T$ as in \cref{lem:hits}:
\begin{enumerate}[label=(\alph*)]
\item $K\le2pq$ and $N_i\le10pqz_i$ for all levels $i$, except with probability at
most $n^{-16}$;
\item $\E N_i\le2pqz_i$ and $\E\,O_{ij}\le8p\,(pqz_i)(pqz_j)$ for all levels $i,j$.
\end{enumerate}
\end{corollary}

\begin{proof}
By~\eqref{eq:r}, $pq\ge pqz_i\ge\frac12e^{L/8}$ for all $i$; so the failure
probabilities in \cref{lem:hits}(a) sum to at most $(k+2)\exp(-\frac{0.38}{2}e^{L/8})
\le n^{-16}$, and~(b) follows from \cref{lem:hits}(b),(c).
\end{proof}

%=============================================================================
\section{The greedy scan in the chosen order}\label{sec:scan}
%=============================================================================

In this section we prove \cref{prop:separation}. Throughout, we fix
$h\in[0,H]$ and a decision tree $T$ of depth at most $q$, without repeated
queries, whose leaves are labeled with orders; $\pi=T(G)$ is the order that $T$
outputs on the graph $G$ of the world. We analyze the greedy scan of $\pi$.

\paragraph{Histories and acceptance probabilities.}
After $t$ steps of the scan ($0\le t\le n$), the vertices $\pi(1),\dots,\pi(t)$
have been scanned; let $A_t$ be the set of those accepted. For a type $\tau$ let
$X_\tau(t)$ be the number of vertices of type $\tau$ in $A_t$; for a level $i$ we
write $X_{i,\pm}(t)$ and $S_i(t)=X_{i,+}(t)+X_{i,-}(t)$, and recall that
$X_{0,-}=0$. We measure counts in units of $1/p$ and define the \emph{mass} and
the \emph{lead} of level $i$,
\[
  M_i(t)=p\,S_i(t),\qquad B_i(t)=p\,\bigl(X_{i,+}(t)-X_{i,-}(t)\bigr).
\]
Note that $p\,\MG(\pi)=\sum_iM_i(n)$ and that $A_n$ is an independent set.

\begin{definition}[History]\label{def:history}
For $0\le t\le n$, the \emph{history} $\cF_t$ is generated by the final exposure
$\cE_Q$ of $T$ (\cref{def:exposure}), the types of $\pi(1),\dots,\pi(t)$, and the hit
and retention bits of all pairs inside $\{\pi(1),\dots,\pi(t)\}$.
\end{definition}

The exposure $\cE_Q$ determines the transcript of $T$, and hence the order
$\pi$; therefore $A_t$ and all counts at time $t$ are determined by $\cF_t$, and
$\cF_0\subseteq\cF_1\subseteq\dots\subseteq\cF_n$. The extra information in $\cF_t$
(beyond the transcript) is revealed only for the analysis; it is not available to
the algorithm. A vertex is \emph{touched} if it is touched by $T$
(\cref{sec:hits}).

\begin{lemma}[Acceptance probabilities]\label{lem:accept}
Let $0\le t<n$, let $x=\pi(t+1)$, and for a type $\tau$ let
\[
  P_\tau(t)=\Pr\bigl[x\text{ is accepted and has type }\tau\bigm|\cF_t\bigr].
\]
\begin{enumerate}[label=(\alph*)]
\item If $x$ is touched, then $\sum_uP_{(i,u)}(t)\le\ind[\lev(x)=i]$ for every level
$i$, where $\lev(x)$ is the level of $x$.
\item If $x$ is untouched, then
$P_\tau(t)=\mu_\tau\prod_{y}\bigl(1-pW_{\tau,\tau(y)}\bigr)$, where the product is
over the vertices $y\in A_t$ such that $\{x,y\}$ was not queried by $T$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $x$ is touched, its type is part of $\cE_Q$, which gives~(a). Suppose that $x$
is untouched. As in \cref{lem:deferred}, conditioning on $\cF_t$ fixes finitely
many coordinates of the product distribution of the world and leaves the others
with their original distribution. The type of $x$ is not among the fixed
coordinates, so it is distributed according to $\mu$. For $y\in A_t$, the pair
$\{x,y\}$ is not inside the scanned prefix; its bits are fixed only if $T$ queried
it, in which case it was not a hit (as $x$ is untouched) and hence is a
non-edge. Otherwise its hit and retention bits are fresh, so that, given the type
$\tau$ of $x$, it is an edge with probability $pW_{\tau,\tau(y)}$, independently for
different $y$. The vertex $x$ is accepted if and only if it has no edge to
$A_t$.
\end{proof}

If $x$ and all its pairs to $A_t$ were fresh, the probability in~(b) would be the
\emph{ideal acceptance rate}
\begin{equation}\label{eq:ideal}
  F_\tau(t)=\mu_\tau\prod_{y\in A_t}\bigl(1-pW_{\tau,\tau(y)}\bigr)
  =\mu_\tau\prod_\nu\bigl(1-pW_{\tau\nu}\bigr)^{X_\nu(t)}.
\end{equation}
Crucially, $F_\tau(t)$ is computed from the \emph{actual} counts of the scan; we
never compare the scan with a second, idealized trajectory.

\begin{lemma}[Total discrepancy]\label{lem:discrepancy}
For every level $i$,
\[
  \sum_{t<n}\sum_{u}\bigl|P_{(i,u)}(t)-F_{(i,u)}(t)\bigr|\le N_i+2Kz_i+pq\,z_i.
\]
In particular, if $K\le2pq$ and $N_i\le10pqz_i$, the sum is at most $15pq\,z_i$.
\end{lemma}

\begin{proof}
At a touched arrival $x$ we have $\sum_uP_{(i,u)}\le\ind[\lev(x)=i]$ and
$\sum_uF_{(i,u)}\le\sum_u\mu_{(i,u)}=z_i$, so the inner sum is at most
$\ind[\lev(x)=i]+z_i$. There are at most $2K$ touched arrivals, of which $N_i$ are at
level $i$; this contributes at most $N_i+2Kz_i$. At an untouched arrival, let $o_t$
be the number of $y\in A_t$ such that $\{x,y\}$ was queried. Removing $o_t$ factors,
each in $[1-p,1]$, from a product of numbers in $[0,1]$ changes the product by at
most $po_t$, so $0\le P_\tau(t)-F_\tau(t)\le\mu_\tau\,po_t$, and the inner sum is at
most $z_ipo_t$. Each queried pair is counted in $o_t$ for at most one $t$, namely the
arrival of its later endpoint, so $\sum_to_t\le q$.
\end{proof}

\paragraph{The drift lemma.}
We follow several quantities of the scan, each of which changes only when a
vertex of a given level is accepted.

\begin{definition}[Level observables]\label{def:observable}
Let $i$ be a level. A \emph{level-$i$ observable} is a process $Q(t)$, $0\le
t\le n$, with $Q(0)=0$, that changes only when a vertex of level $i$ is accepted:
\[
  Q(t+1)-Q(t)=\sum_{u}\ind\bigl[\pi(t+1)\text{ is accepted and has type }(i,u)\bigr]\,
  \delta_u(t),
\]
where the increments $\delta_\pm(t)$ are determined by $\cF_t$ and satisfy
$|\delta_\pm(t)|\le p$. Its \emph{ideal drift} is
$f_Q(t)=\sum_uF_{(i,u)}(t)\,\delta_u(t)$.
\end{definition}

The mass $M_i$ ($\delta_\pm=p$) and the lead $B_i$ ($\delta_\pm=\pm p$) are level-$i$
observables. Define the error scale
\begin{equation}\label{eq:error}
  e_i=15\,p^2q\,z_i+L/\sqrt d=15\,r\,z_i+L z_k,
\end{equation}
where we used~\ref{P1}. For $i\ge1$ we have $e_i\le16Lz_i$, and $e_0\le1/4$ for
large $n$.

\begin{lemma}[Drift lemma]\label{lem:drift}
Let $\mathcal Q$ be a family of at most $3(k+1)$ observables, where $Q\in\mathcal Q$ is a
level-$i_Q$ observable. For all sufficiently large $n$, except with probability at
most $2n^{-16}$, for all $Q\in\mathcal Q$ and all $m\le n$,
\[
  \Bigl|Q(m)-\sum_{t<m}f_Q(t)\Bigr|\le e_{i_Q}.
\]
\end{lemma}

\begin{proof}
Fix $Q$ of level $i$. Its actual drift is
$g_Q(t)=\E[Q(t+1)-Q(t)\mid\cF_t]=\sum_uP_{(i,u)}(t)\delta_u(t)$. The differences
$V_{t+1}=Q(t+1)-Q(t)-g_Q(t)$ form a martingale difference sequence with respect to
$(\cF_t)$, with $|V_{t+1}|\le2p$. By \cref{lem:azuma} with $N=n$, $b=2p$ and
$w=L/\sqrt d$,
\[
  \Pr\Bigl[\max_{m\le n}\Bigl|\sum_{t<m}V_{t+1}\Bigr|\ge\frac{L}{\sqrt d}\Bigr]
  \le2n\exp\Bigl(-\frac{L^2}{8\,np^2d}\Bigr)=2ne^{-L^2/8},
\]
since $np^2d=1$. Moreover
$|\sum_{t<m}(g_Q(t)-f_Q(t))|\le p\sum_t\sum_u|P_{(i,u)}(t)-F_{(i,u)}(t)|\le15p^2qz_i$
whenever $K\le2pq$ and $N_i\le10pqz_i$, by \cref{lem:discrepancy}. The failure
probability is at most $n^{-16}$ (\cref{cor:hits}) plus $3(k+1)\cdot2ne^{-L^2/8}\le
n^{-16}$.
\end{proof}

The martingale bound is applied unconditionally; the hit and touched counts enter
only through the deterministic estimate of \cref{lem:discrepancy}. Two further
simple consequences will be used. First, since $\sum_uF_{(i,u)}(t)\le z_i$, the
ideal drift of $M_i$ is at most $pz_i$, so on the event of \cref{lem:drift}
\begin{equation}\label{eq:mass-exposure}
  M_i(m)\le p\,m\,z_i+e_i\qquad(m\le n).
\end{equation}
Second, every term in the bound of \cref{lem:discrepancy} carries the factor
$z_i$: the terms $2Kz_i$ and $pq\,z_i$ explicitly, and $N_i$ because
$N_i\le10pq\,z_i$. The algorithm may rearrange all the vertices it has touched,
but only a fraction of about $z_i$ of them belong to level $i$; and its queried
non-hits affect level $i$ only through the probability $z_i$ that an untouched
arrival has level $i$.

\paragraph{Factorization and an exact cancellation.}
Fix a positive level $1\le i\le k$. Define
\begin{gather*}
  \lambda_i=\frac{1-p}{1-pc_i},\qquad C_i(t)=(1-pc_i)^{S_i(t)},\qquad
  R_{i,+}(t)=\lambda_i^{X_{i,-}(t)},\qquad R_{i,-}(t)=\lambda_i^{X_{i,+}(t)},\\
  Z_i(t)=R_{i,+}(t)-R_{i,-}(t),\qquad
  D_{i,u}(t)=\prod_{j\in\{i-1,i+1\}\cap[0,k]}\ \prod_{v=\pm}
    \bigl(1-pa(1-\gamma_{\max(i,j)}uv)\bigr)^{X_{j,v}(t)} .
\end{gather*}
The factor $D_{i,u}$ is the probability that a fresh vertex of type $(i,u)$ avoids
the accepted vertices of the two neighboring levels (its \emph{external
availability}). The factor $C_iR_{i,u}$ is the probability that it avoids the
accepted vertices of its own level: $C_i$ is the part common to both signs, and
$R_{i,u}$ is the extra cost of opposite-sign blockers. We call $Z_i$ the
\emph{availability gap}.

\begin{lemma}[Factorization and exact cancellation]\label{lem:cancel}
For $1\le i\le k$ and $0\le t\le n$:
\begin{enumerate}[label=(\alph*)]
\item $F_{(i,u)}(t)=\frac{z_i}{2}\,C_i(t)\,R_{i,u}(t)\,D_{i,u}(t)$ for $u=\pm$.
\item $p/2\le1-\lambda_i\le p$, and $Z_i(t)>0$ if and only if $X_{i,+}(t)>X_{i,-}(t)$.
\item $Z_i$ is a level-$i$ observable, with increments
$\delta_+=(1-\lambda_i)R_{i,-}$ and $\delta_-=-(1-\lambda_i)R_{i,+}$, and its ideal
drift is
\begin{equation}\label{eq:gap-drift}
  f_{Z_i}(t)=\frac{z_i}{2}\,(1-\lambda_i)\,(1-p)^{S_i(t)}\,
  \bigl(D_{i,+}(t)-D_{i,-}(t)\bigr).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By~\eqref{eq:kernel}, the accepted vertices of level $i$ contribute
$(1-pc_i)^{X_{i,u}}(1-p)^{X_{i,-u}}=(1-pc_i)^{S_i}\lambda_i^{X_{i,-u}}=C_iR_{i,u}$ to
the product in~\eqref{eq:ideal}, the neighboring levels contribute $D_{i,u}$, and
all other levels contribute $1$.
(b) We have $1-\lambda_i=p(1-c_i)/(1-pc_i)$ and $c_i\le1/2$; and $\lambda_i<1$.
(c) Accepting a vertex of sign $+$ increases $X_{i,+}$ by one and so multiplies
$R_{i,-}$ by $\lambda_i$; this increases $Z_i$ by $(1-\lambda_i)R_{i,-}\in[0,p]$.
Symmetrically for sign $-$. Hence, by~(a),
\[
  f_{Z_i}=F_{(i,+)}(1-\lambda_i)R_{i,-}-F_{(i,-)}(1-\lambda_i)R_{i,+}
  =\frac{z_i}{2}(1-\lambda_i)\,C_iR_{i,+}R_{i,-}\,(D_{i,+}-D_{i,-}),
\]
and $C_iR_{i,+}R_{i,-}=(1-pc_i)^{S_i}\lambda_i^{S_i}=(1-p)^{S_i}$.
\end{proof}

\paragraph{How to read \cref{lem:cancel}.} Internal competition favors whichever
sign is ahead: a plus acceptance blocks a fraction $p$ of the later minus
candidates but only a fraction $pc_i$ of the later plus candidates. One might
expect this positive feedback to show up in the drift of the availability gap.
It does not: in~\eqref{eq:gap-drift} the gain from plus acceptances and the loss
from minus acceptances carry \emph{exactly} the same internal factor, and only the
external bias $D_{i,+}-D_{i,-}$ survives. The feedback acts on the lead instead: by
(a), the ideal drift of $B_i$ is
$p(F_{(i,+)}-F_{(i,-)})=\frac{pz_i}{2}C_i(R_{i,+}D_{i,+}-R_{i,-}D_{i,-})$, which is
driven by $Z_i$. Consequently, without external bias $Z_i$ only fluctuates, and
the lead grows only by the integral of these fluctuations; at the top level this
integral stays small over the length of the scan (\cref{lem:null}). With
external bias, $Z_i$ grows steadily, and the lead integrates it. Because we
follow the actual counts, these statements hold, with high probability, for the
order chosen by the algorithm.

\paragraph{A reinforced urn.} The cancellation has a classical counterpart.
Consider a two-color urn in which, at each step, a ball is added whose color $u$
is chosen with probability proportional to $w(X_u)$, where $X_u$ is the number of
balls of color $u$ added so far. Then $W(X_+)-W(X_-)$, where
$W(m)=\sum_{j<m}1/w(j)$, is a martingale (see, e.g.,
\cite[Lemma~1.1]{Tarres11}). With $w(j)=\lambda_i^{-j}$ we have
$W(m)=(1-\lambda_i^m)/(1-\lambda_i)$, so that
$Z_i=(1-\lambda_i)\bigl(W(X_{i,+})-W(X_{i,-})\bigr)$, and by \cref{lem:cancel}(a)
the ideal acceptance rates are
$F_{(i,u)}=\frac{z_i}{2}(1-p)^{S_i}D_{i,u}\,w(X_{i,u})$. Thus, if the external
factors $D_{i,\pm}$ were equal, the ideal dynamics of level $i$ would be such an
urn, slowed down by a factor common to both signs, and \cref{lem:cancel}(c)
computes the drift that unequal external factors add to its martingale. Since
$\sum_j1/w(j)<\infty$, an unbiased urn of this kind that runs forever eventually
adds balls of only one color, almost surely~\cite{Tarres11}. Under $\cD_0$ the
top level may also develop a lead; what keeps its mass small is that the lead
grows at a rate proportional to $Z_k$, which stays within the error $e_k$, and
the scan is too short for this to add up to much.

\paragraph{The null distribution.}
Under $\cD_0$ the top level receives no external bias, so by \cref{lem:cancel}
its availability gap has zero ideal drift.

\begin{lemma}[Null distribution]\label{lem:null}
Let $h=0$. Suppose the conclusions of \cref{lem:caps} hold, and those of
\cref{lem:drift} hold for $Z_k$ and $B_k$. Then $p\,\MG(\pi)\le12kL^3+44L\le77kL^3$.
\end{lemma}

\begin{proof}
For $i<k$, the cap~\eqref{eq:cap-mass} applied to the independent set $A_n$ gives
$M_i(n)\le12L/c_i=12L^3$. At the top level there is no level $k+1$ and
$\gamma_k=h=0$, so $D_{k,+}=D_{k,-}=(1-pa)^{S_{k-1}}=:D_k$. By~\eqref{eq:gap-drift}
the ideal drift of $Z_k$ vanishes, so $|Z_k(t)|\le e_k$ for all $t$. The ideal
drift of $B_k$ is $\frac{pz_k}{2}C_kD_k\,Z_k(t)$, of absolute value at most
$\frac{pz_k}{2}e_k$, so
\[
  |B_k(n)|\le e_k+\frac{pnz_k}{2}e_k
  =\Bigl(z_k+\frac{pnz_k^2}{2}\Bigr)(15r+L)\le\frac32\cdot16L=24L,
\]
using~\eqref{eq:error}, $pnz_k^2=dz_k^2=1$, $z_k\le1$ and $r\le1$. Finally,
by~\eqref{eq:cap-min},
\[
  M_k(n)=|B_k(n)|+2\min\bigl(pX_{k,+}(n),pX_{k,-}(n)\bigr)\le24L+20L .
\]
Summing over the levels gives $p\,\MG(\pi)\le12kL^3+44L$, which is at most
$77kL^3$ (the constant of the formal proof) because $k\ge2$ and $L\ge1$.
\end{proof}

\paragraph{The alternative distribution.}
Let $h=H$. We show that the lead is passed up the hierarchy. Define the
\emph{time scales}
\[
  U_i=\Bigl\lceil\frac1{pz_i}\Bigr\rceil\ (1\le i\le k),\qquad
  T_0=\Bigl\lceil\frac1p\Bigr\rceil,\qquad
  T_i=\Bigl\lceil\frac{a}{pz_{i+1}}\Bigr\rceil\ (1\le i<k),\qquad T_k=n.
\]
At time $U_i$ about $1/p$ vertices of level $i$ have been scanned, so acceptances
at level $i$ begin to interact. The deadline $T_i$ is much later than $U_i$, but
still before level $i+1$ becomes relevant: up to $T_i$ only about $a/p$ vertices
of level $i+1$ have been scanned. \Cref{fig:timescales} illustrates these scales.
The ratios of consecutive time scales are
\[
  \frac{T_0}{U_1}\approx s,\qquad\frac{T_{i-1}}{U_i}\approx a=L^{-4}\ \ (2\le i\le k),\qquad
  \frac{T_i}{U_i}\approx\frac as\ \ (1\le i<k),\qquad\frac n{U_k}\approx\sqrt d .
\]
The first two say that when the lead of level $i-1$ is established, level $i$ has
seen only a small fraction of the roughly $1/p$ vertices after which its own
competition starts. The last two say that this competition then has a long time
to be decided, before level $i+1$ becomes relevant or the scan ends.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,lab/.style={font=\small}]
  \draw[->] (0,0) -- (14.6,0) node[right,lab]{$t$};
  \foreach \x/\l in {0.6/1, 1.6/T_0, 3.8/U_1, 5.4/T_1, 7.6/U_2, 9.2/T_2, 12.3/U_k, 14.0/n}
    {\draw (\x,0.08) -- (\x,-0.08) node[below,lab]{$\l$};}
  \node[lab] at (10.75,-0.35) {$\cdots$};
  % level 0
  \draw[thick,gray] (0.6,0.5) -- (1.6,0.5);
  \node[lab,anchor=east] at (0.5,0.5) {level $0$};
  % level 1
  \draw[thick,blue!60] (1.6,1.0) -- (3.8,1.0);
  \draw[very thick,blue!80!black] (3.8,1.0) -- (5.4,1.0);
  \node[lab,anchor=east] at (0.5,1.0) {level $1$};
  % level 2
  \draw[thick,blue!60] (5.4,1.5) -- (7.6,1.5);
  \draw[very thick,blue!80!black] (7.6,1.5) -- (9.2,1.5);
  \node[lab,anchor=east] at (0.5,1.5) {level $2$};
  \node[lab] at (10.75,2.0) {$\cdots$};
  % level k
  \draw[thick,blue!60] (10.8,2.5) -- (12.3,2.5);
  \draw[very thick,blue!80!black] (12.3,2.5) -- (14.0,2.5);
  \node[lab,anchor=east] at (0.5,2.5) {level $k$};
  % legend
  \draw[thick,blue!60] (1.0,3.6) -- (1.8,3.6) node[right,lab,black]{from $T_{i-1}$ to $U_i$: the lead of level $i-1$ builds the gap $Z_i$};
  \draw[very thick,blue!80!black] (1.0,3.15) -- (1.8,3.15) node[right,lab,black]{from $U_i$ to $T_i$: the gap produces many acceptances of one sign};
\end{tikzpicture}
\caption{Schematic time scales of the scan under the alternative (logarithmic
time axis). Level $0$ acquires a lead by $T_0$. For $i\ge1$, between $T_{i-1}$ and
$U_i$ the lead of level $i-1$ builds the availability gap $Z_i$ of level $i$;
between $U_i$ and $T_i$ the gap turns into many acceptances of one sign, which
then shut the other sign out. Successive levels are separated by factors $1/s$
in time.}
\label{fig:timescales}
\end{figure}

\begin{lemma}[Timing]\label{lem:timing}
For all sufficiently large $n$ and all $1\le i\le k$:
\begin{enumerate}[label=(T\arabic*)]
\item\label{T1} $1\le pT_0\le1+p\le2$ and $1\le pU_iz_i\le1+pz_i\le2$;
\item\label{T2} $pT_{i-1}z_i\le2a$, and, if $i<k$, $pT_iz_{i+1}\le2a$;
\item\label{T3} $pT_iz_i\ge4$;
\item\label{T4} $T_{i-1}\le U_i\le T_i\le n$;
\item\label{T5} $p(U_i-T_{i-1})z_i\ge1/2$ and $p(T_i-U_i)z_i\ge pT_iz_i/2$;
\item\label{T6} $pT_iz_i\cdot a\gamma_i\ge L^2$ if $i<k$, and $pnz_k\cdot aH=L^6$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $y>0$ and $x\ge0$ we have $x\le y\lceil x/y\rceil\le x+y$; this gives~\ref{T1}
(as $p,pz_i\le1$) and, for $i\ge2$, $pT_{i-1}z_i\le a+pz_i\le2a$, since $pz_i\le
p\le a$. For $i=1$, $pT_0z_1\le2s\le2a$ by~\ref{P2}; this proves~\ref{T2}. For
$i<k$, $pT_iz_i\ge a/s=L^{-4}/s\ge4$ by~\ref{P2}, and $pT_kz_k=dz_k=\sqrt d\ge4$
by~\ref{P1}; this is~\ref{T3}. Then~\ref{T4} follows from
$pT_{i-1}z_i\le2a<1\le pU_iz_i\le2<4\le pT_iz_i$ (and $T_i\le n$ because
$pT_iz_{i+1}\le2a<1\le pnz_{i+1}$ for $i<k$), and~\ref{T5} follows from the same
inequalities. For~\ref{T6}, $pT_iz_i\ge a/s$ and $a\gamma_i=a\theta=L^6s$ give
$pT_iz_i\,a\gamma_i\ge aL^6=L^2$, while $pnz_k\,aH=dz_k\cdot L^6z_k=L^6$
by~\ref{P1}.
\end{proof}

We use the targets
\begin{equation}\label{eq:targets}
  g_i=\frac{e^{-4}}{128}\,a\gamma_i\quad(1\le i\le k),\qquad
  M^\star_i=100L\ (1\le i<k),\qquad M^\star_k=L^5 .
\end{equation}
Here $g_i$ is the availability gap that we will establish at level $i$, and
$M^\star_i$ the mass that this gap produces by the deadline $T_i$.

\begin{lemma}[Passing the lead]\label{lem:passage}
Let $h=H$ and let $n$ be sufficiently large. Suppose the conclusions of
\cref{lem:caps} hold, and those of \cref{lem:drift} hold for $M_i$ ($0\le i\le k$)
and $Z_i$ ($1\le i\le k$). Then
\begin{enumerate}[label=(\alph*)]
\item $B_i(m)\ge1/4$ for all $0\le i<k$ and all $T_i\le m\le n$;
\item $M_k(n)\ge L^5$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Level $0$.} All level-$0$ vertices have sign $+$, so $B_0=M_0$, which is
nondecreasing. Every factor in~\eqref{eq:ideal} for $\tau=(0,+)$ is at least
$1-p(c_0+2a)$, and at most $t$ vertices are accepted by time $t$, so
$F_{(0,+)}(t)\ge z_0(1-p(c_0+2a))^t$. For $t\le T_0$ we have $p(c_0+2a)t\le
2(c_0+2a)\le6/L$ by~\ref{T1}, so $F_{(0,+)}(t)\ge z_0e^{-12/L}\ge1/2$, using
\cref{fact:calc}(c) and $z_0\ge3/4$. Hence the sum of the ideal drifts of $M_0$ up
to $T_0$ is at least $pT_0/2\ge1/2$, and $M_0(T_0)\ge1/2-e_0\ge1/4$. This
proves~(a) for $i=0$.

Now let $1\le i\le k$, and assume that~(a) holds for $i-1$. We prove four claims
about level $i$; the third claim for $i=k$ is~(b), and the fourth proves~(a) for
$i<k$.

\emph{Claim 1 (external bias): for all $t<T_i$, (i) $D_{i,\pm}(t)\ge1/2$; (ii)
$|D_{i,+}(t)-D_{i,-}(t)|\le4a\gamma_i(12L^3+\frac1{16})$; and (iii) if $t\ge T_{i-1}$,
then $D_{i,+}(t)-D_{i,-}(t)\ge a\gamma_i/8$.} By~\eqref{eq:cap-mass},
$M_{i-1}(t)\le12L^3$. If $i<k$, then by~\eqref{eq:mass-exposure} and~\ref{T2},
$M_{i+1}(t)\le M_{i+1}(T_i)\le pT_iz_{i+1}+e_{i+1}\le2a+16Lz_{i+1}\le\frac1{16}$; if
$i=k$, there is no level $i+1$. Each factor of $D_{i,u}$ is at least $1-2pa\ge
e^{-4pa}$, so $D_{i,u}\ge\exp(-4a(M_{i-1}+M_{i+1}))\ge e^{-1/2}\ge1/2$, since
$4a(12L^3+\frac1{16})\le52/L\le\frac12$. Next, pairing the factors of the two signs,
\[
  \ln\frac{D_{i,+}}{D_{i,-}}=\sum_{j\in\{i-1,i+1\}}\varphi(\gamma_{\max(i,j)})\,B_j,
  \qquad
  \varphi(\gamma)=\frac1p\ln\frac{1-pa(1-\gamma)}{1-pa(1+\gamma)} .
\]
By \cref{fact:calc}(d), $2a\gamma\le\varphi(\gamma)\le4a\gamma$. The couplings satisfy
$\gamma_{i+1}\le\gamma_i$ (as $H\le\theta$), and $|B_j|\le M_j$; hence
$|\ln(D_{i,+}/D_{i,-})|\le4a\gamma_i(12L^3+\frac1{16})$, which gives~(ii) by
\cref{fact:calc}(d). If $t\ge T_{i-1}$, then $B_{i-1}(t)\ge1/4$ by the induction
hypothesis, so $\ln(D_{i,+}/D_{i,-})\ge2a\gamma_i\cdot\frac14-4a\gamma_i\cdot\frac1{16}
=a\gamma_i/4$, and by \cref{fact:calc}(d) again $D_{i,+}-D_{i,-}\ge a\gamma_i/8$.

\emph{Claim 2 (availability gap): $Z_i(m)\ge g_i$ for all $U_i\le m\le T_i$.} We bound
the ideal drift~\eqref{eq:gap-drift} from below in three periods.
\begin{itemize}
\item For $t<T_{i-1}$: by Claim~1(ii), $1-\lambda_i\le p$ and $(1-p)^{S_i}\le1$,
\[f_{Z_i}(t)\ge-\tfrac{pz_i}{2}\cdot4a\gamma_i\bigl(12L^3+\tfrac1{16}\bigr).\]
\item For $T_{i-1}\le t<U_i$: by~\eqref{eq:mass-exposure} and~\ref{T1},
$M_i(t)\le pU_iz_i+e_i\le1+pz_i+16Lz_i\le2$, so $(1-p)^{S_i(t)}\ge e^{-2M_i(t)}\ge
e^{-4}$ by \cref{fact:calc}(c). Together with $1-\lambda_i\ge p/2$ and
Claim~1(iii),
\[f_{Z_i}(t)\ge\tfrac{z_i}{2}\cdot\tfrac p2\cdot e^{-4}\cdot\tfrac{a\gamma_i}8
=\tfrac{e^{-4}}{32}\,pz_i\,a\gamma_i .\]
\item For $U_i\le t<T_i$: $f_{Z_i}(t)\ge0$ by Claim~1(iii), since $T_{i-1}\le U_i$.
\end{itemize}
Summing, and using~\ref{T2}, \ref{T5} and the drift lemma, for $U_i\le m\le T_i$,
\[
  Z_i(m)\ \ge\ -pT_{i-1}z_i\cdot2a\gamma_i\Bigl(12L^3+\frac1{16}\Bigr)
  +p(U_i-T_{i-1})z_i\cdot\frac{e^{-4}a\gamma_i}{32}-e_i
  \ \ge\ a\gamma_i\Bigl(\frac{e^{-4}}{64}-\frac{52}{L}-\frac{16}{L}\Bigr)\ \ge\ g_i .
\]
Here we used $2a\cdot2a(12L^3+\frac1{16})\le52a^2L^3=52a/L$; the bound
$e_i\le16Lz_i\le16a\gamma_i/L$, which holds because $a\gamma_i\ge L^6z_i$ (for $i<k$,
$a\gamma_i=L^6s\ge L^6z_i$, and $aH=L^6z_k$); and finally $68/L\le e^{-4}/128$ for
large $L$.

\emph{Claim 3 (amplification): $M_i(T_i)\ge M^\star_i$.} Suppose not. Then $M_i(t)<M^\star_i$
for all $t\le T_i$, so $pc_iS_i(t)\le c_iM^\star_i\le100/L\le1/4$ (note $c_iM^\star_i=100/L$
for $i<k$ and $c_kM^\star_k=1/L$), and therefore $C_i(t)\ge e^{-1/2}\ge1/2$ by
\cref{fact:calc}(c). For $U_i\le t<T_i$ we have $R_{i,+}(t)\ge Z_i(t)\ge g_i$ by
Claim~2 (as $R_{i,-}\ge0$) and $D_{i,+}(t)\ge1/2$ by Claim~1, so
\cref{lem:cancel}(a) gives
$F_{(i,+)}(t)\ge\frac{z_i}2\cdot\frac12\cdot g_i\cdot\frac12=z_ig_i/8$, and the ideal
drift of $M_i$ is at least $pz_ig_i/8$. By the drift lemma,~\ref{T5} and~\ref{T6},
\[
  M_i(T_i)\ \ge\ p(T_i-U_i)z_i\cdot\frac{g_i}{8}-e_i
  \ \ge\ \frac{e^{-4}}{2048}\,pT_iz_i\,a\gamma_i-16L
  \ \ge\
  \begin{cases}
    \frac{e^{-4}}{2048}L^2-16L\ \ge\ 100L & (i<k),\\[2pt]
    \frac{e^{-4}}{2048}L^6-16L\ \ge\ L^5 & (i=k),
  \end{cases}
\]
for large $L$, contradicting the assumption.

\emph{Claim 4 (persistence, $i<k$): $B_i(m)\ge1/4$ for $T_i\le m\le n$.} By Claims~2
and~3, $Z_i(T_i)>0$ and $M_i(T_i)\ge100L$, so $X_{i,+}(T_i)>X_{i,-}(T_i)$ by
\cref{lem:cancel}(b), and $pX_{i,+}(T_i)\ge50L$. For $m\ge T_i$ the count
$X_{i,+}(m)$ can only be larger, so $pX_{i,+}(m)>10L$, and the cap~\eqref{eq:cap-min}
applied to $A_m$ forces $pX_{i,-}(m)\le10L$. Hence $B_i(m)\ge40L\ge1/4$.
\end{proof}

\begin{proof}[Proof of \cref{prop:separation}]
Apply \cref{lem:drift} to the family consisting of $M_i,B_i$ ($0\le i\le k$) and
$Z_i$ ($1\le i\le k$), which has at most $3(k+1)$ members. Together with
\cref{lem:caps} and \cref{cor:promise}, all the required events hold except with
probability at most $2n^{-16}+3n^{-17}+n^{-16}\le4n^{-16}$, and on these events
$G\in\cG_n$. Under $\cD_0$, \cref{lem:null} gives $p\,\MG(\pi)\le77kL^3$. Under
$\cD_H$, \cref{lem:passage}(b) gives $p\,\MG(\pi)\ge M_k(n)\ge L^5$.
\end{proof}

%=============================================================================
\section{An enhanced oracle with a forest of hidden signs}\label{sec:oracle}
%=============================================================================

We now turn to \cref{prop:indist}. Throughout this section and the next we fix a
test $T$ of depth at most $q$ without repeated queries (\cref{fact:norepeat}). We
run $T$ inside an \emph{enhanced experiment}: $T$ receives exactly the answers it
would receive on the graph, while an observer records additional information.
Since the record determines the output of $T$, it suffices to show that the
distribution of the record barely depends on $h$. A pair $\{x,y\}$ is
\emph{interacting} if the levels of $x$ and $y$ are both positive and are equal or
consecutive.

\paragraph{Conditioning on the levels.}
The levels of the vertices are part of the world, and their joint distribution
does not depend on $h$. For an assignment $\mathcal L$ of levels to the vertices, we
write $\Pr\nolimits_h^{(\mathcal L)}$ for probabilities conditional on the levels being $\mathcal L$.
Under $\Pr\nolimits_h^{(\mathcal L)}$, the signs of the positive-level vertices are independent
uniform signs, and level-$0$ vertices have sign $+$. By
\cref{lem:fisher-test}(c), it suffices to bound the \emph{average} Fisher
information
\begin{equation}\label{eq:avg-info}
  \overline{\cI}(h)=\sum_{\mathcal L}\Pr[\text{levels}=\mathcal L]\;\cI^{(\mathcal L)}(h),
\end{equation}
where $\cI^{(\mathcal L)}(h)$ is the Fisher information of the record of the enhanced
experiment under $\Pr\nolimits_h^{(\mathcal L)}$. In effect, the observer knows all the levels from
the start. The test $T$ does not: its queries depend only on its answers.

\paragraph{The enhanced world.}
Given the levels and the signs $\xi_x$ of all vertices, the enhanced world has,
for every pair $e=\{x,y\}$, independently:
\begin{itemize}
\item a hit bit $\mathsf H_e$, equal to $1$ with probability $p$;
\item if $e$ is interacting, a \emph{product bit} $\mathsf Y_e\in\{\pm1\}$: if $x$ and $y$
have the same level, $\mathsf Y_e=\xi_x\xi_y$ (an \emph{exact product}); if their levels
are $j-1$ and $j$, then $\mathsf Y_e=\xi_x\xi_y$ with probability $(1+\gamma_j)/2$ and
$\mathsf Y_e=-\xi_x\xi_y$ otherwise (a \emph{noisy product}), so that
$\Pr[\mathsf Y_e=-1]=\frac12(1-\gamma_j\,\xi_x\xi_y)$;
\item a retention bit $\mathsf R_e$: if $e$ is interacting with both endpoints at
level $i$, then $\mathsf R_e=1$ with probability $c_i$ if $\mathsf Y_e=+1$ and with
probability $1$ if $\mathsf Y_e=-1$; if $e$ is interacting with endpoints at
consecutive levels, then $\mathsf R_e=1$ with probability $2a$ if $\mathsf Y_e=-1$ and
with probability $0$ if $\mathsf Y_e=+1$; if $e$ is not interacting, then $\mathsf R_e=1$
with probability $W_{\tau(x)\tau(y)}$.
\end{itemize}

\begin{lemma}[Adjacency marginal]\label{lem:marginal}
For every $h$ and $\mathcal L$, the joint distribution of the types and of the bits
$(\mathsf H_e,\mathsf R_e)_e$ in the enhanced world is the same as in the world of
\cref{def:Dh}, conditioned on the levels being $\mathcal L$. In particular, the graph
$\{e:\mathsf H_e\mathsf R_e=1\}$ has the distribution of $\cD_h$ conditioned on the levels.
\end{lemma}

\begin{proof}
It suffices to check that, given the signs, each retention bit is $1$ with
probability $W_{\tau(x)\tau(y)}$. For an interacting pair at a single level $i$
this probability is $c_i$ if $\xi_x=\xi_y$ and $1$ otherwise. For an interacting
pair at levels $j-1,j$ it is $2a\cdot\frac12(1-\gamma_j\xi_x\xi_y)=a(1-\gamma_j\xi_x\xi_y)$.
Both agree with~\eqref{eq:kernel}, and so does the non-interacting case by
definition.
\end{proof}

\paragraph{The protocol.}
The observer maintains the following data.
\begin{itemize}
\item The set of \emph{touched} vertices, each with its \emph{touch time}; touches
are numbered consecutively.
\item A partition of the touched positive-level vertices into \emph{nodes}. Each
node $v$ has a \emph{representative}, its first touched member, whose sign we
denote by $\xi_v$; each member $x$ of $v$ has a known \emph{relative sign}
$\eps_x\in\{\pm1\}$ such that $\xi_x=\eps_x\xi_v$. The touch time of a node is the
touch time of its representative.
\item A set of \emph{links}. A link joins a \emph{child} node $c$ to its
\emph{parent} node $\parent(c)$ and has a \emph{coefficient} $\beta_c$.
\item The set of \emph{known} nodes, whose signs have been disclosed; all other
nodes are \emph{hidden}. Level-$0$ vertices, whose signs are $+$, are not part of
any node and are considered known.
\item A \emph{load} $m_v\ge0$ for every node, initially $0$.
\end{itemize}

\paragraph{Disclosures.} Let $\rho=L\theta$. To \emph{disclose} a hidden node $x$,
the observer considers its \emph{hidden path} $x=v_0,v_1,\dots,v_m$, where
$v_{j+1}=\parent(v_j)$ and the path stops at the first node $v_m$ that is a root or
whose parent is known. It adds $\rho^{2j}$ to the load $m_{v_j}$ for
$1\le j\le m$, and then reveals $\xi_x$; the node $x$ becomes known. (Disclosing a
known node does nothing.) After every disclosure, the observer applies the
\emph{extra-disclosure rule}: as long as some hidden node has load at least $1$,
it discloses, in the same way, the hidden node of load at least $1$ with the
earliest touch time. Disclosures caused by this rule are \emph{extra}; all
others are \emph{ordinary}. The rule terminates, since every disclosure makes a
node known.

The loads keep track of how much evidence has accumulated below a node; the
weight $\rho^{2j}$ is the squared correlation over $j$ links of strength $\theta$
(\cref{sec:signs}), inflated by $L^{2j}$ to leave room in the estimates of
\cref{sec:info}. Disclosing a heavily loaded node cuts it, and everything below
it, off from the rest of its tree (\cref{fig:loads}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,lab/.style={font=\small}]
  % side branches (other parts of the tree)
  \foreach \y in {1.3,2.6} {
    \draw[gray] (0,\y) -- (1.1,\y-0.55); \fill[gray] (1.1,\y-0.55) circle (1.6pt);
    \draw[gray] (1.1,\y-0.55) -- (1.9,\y-0.95); \fill[gray] (1.9,\y-0.95) circle (1.6pt);
  }
  \draw[gray] (0,3.9) -- (1.1,3.35); \fill[gray] (1.1,3.35) circle (1.6pt);
  \draw[gray] (0,3.9) -- (0,4.7); \fill[gray] (0,4.7) circle (1.6pt);
  \draw[gray] (0,0) -- (1.1,-0.55); \fill[gray] (1.1,-0.55) circle (1.6pt);
  % hidden path
  \draw[blue!50!black,very thick] (0,0) -- (0,2.6);
  \draw[gray] (0,2.6) -- (0,3.9);
  \foreach \y/\i in {0/0,1.3/1,2.6/2} {
    \draw[blue!50!black,thick,fill=white] (0,\y) circle (4pt);
    \node[lab,anchor=west] at (0.2,\y+0.18) {$v_{\i}$};
  }
  \fill[blue!50!black] (0,3.9) circle (4pt);
  \node[lab,anchor=west] at (0.2,4.05) {known};
  \node[lab,anchor=east,green!40!black] at (-0.35,0) {disclose $x=v_0$};
  \node[lab,anchor=east,green!40!black] at (-0.35,1.3) {load $+\rho^2$};
  \node[lab,anchor=east,green!40!black] at (-0.35,2.6) {load $+\rho^4$};
  \node[lab,anchor=east] at (-0.35,3.9) {the path stops below};
\end{tikzpicture}
\caption{A disclosure and its hidden path, drawn with parents above children
(the vertical position is unrelated to the levels).
Open circles are hidden nodes, the filled circle is a known node, and gray
branches are other parts of the tree. Disclosing $x$ adds $\rho^{2j}$ to the load of
the $j$-th node above $x$ on the hidden path; the path stops below the first
known node, which separates $x$ from the rest of the tree.}
\label{fig:loads}
\end{figure}

\paragraph{Handling a query.} The observer runs $T$. When $T$ asks a query
$e=\{x,y\}$, where we name the endpoints so that $x<y$, the observer performs the
following steps.
\begin{enumerate}[label=\arabic*.]
\item \emph{Hit.} Reveal $\mathsf H_e$. If $\mathsf H_e=0$, give $T$ the answer $0$; the
query is finished.
\item \emph{Old--old disclosures.} If $x$ and $y$ were both touched before this
query and $e$ is interacting, disclose the node of $x$ and then the node of $y$.
\item \emph{Touching.} If an endpoint is untouched, let the \emph{child} $c$ be $y$
if $y$ is untouched and $x$ otherwise, and let $o$ be the other endpoint. Touch
$o$ if it is untouched, and then touch $c$. A newly touched positive-level vertex
forms a new node by itself, except in case~4(i) below.
\item \emph{Product.} If $e$ is interacting, reveal $\mathsf Y_e$. If step~3 created a
child $c$, then:
\begin{enumerate}[label=(\roman*)]
\item if $x$ and $y$ have the same level, $c$ joins the node of $o$, with relative
sign $\eps_c=\mathsf Y_e\eps_o$;
\item if their levels are consecutive, say $j-1$ and $j$, the node of $c$ becomes a
child of the node of $o$, with coefficient $\beta_c=\mathsf Y_e\eps_o\gamma_j$.
\end{enumerate}
\item \emph{Level-one disclosures.} For each endpoint of $e$ that was untouched
before this query and has level $1$ (first $x$, then $y$), disclose its node.
\item \emph{Retention.} Reveal $\mathsf R_e$ and give $T$ the answer $\mathsf R_e$.
\end{enumerate}
The \emph{record} of the experiment is the sequence of all revealed values.
Which value is revealed next is determined by the levels and the record so far;
it does not depend on $h$.

\paragraph{Why the protocol looks like this.} The steps are designed so that the
posterior distribution of the hidden signs keeps the forest form described in
\cref{sec:overview}; this is proved in \cref{lem:posterior} below.
\begin{itemize}
\item A product bit between two vertices that are both already touched would
tie together two nodes that are already in the forest, and could close a cycle.
Step~2 therefore discloses both nodes first, so that the product bit then
involves only known signs.
\item If an endpoint is untouched, its sign is uniform and independent of
everything observed so far, so the product bit is a fair coin whatever the
other signs are; it carries no information when it is revealed. It does leave a
trace, namely a new link, and this link can make a later disclosure
informative. For instance, if two hidden signs are joined by a link of strength
$h$, disclosing one of them reveals nothing about $h$, but disclosing the second
one then tests their correlation.
\item Level~$1$ needs special treatment. All level-$0$ vertices have sign $+$, so
a hit between a level-$0$ vertex and a level-$1$ vertex of sign $\xi$ is retained
with probability $a(1-\theta\xi)$: its retention bit is a noisy observation of a
\emph{single} sign. Step~5 discloses every level-$1$ vertex in the query in
which it is touched, before the retention bit is revealed, so that these
observations never involve hidden signs. The disclosure comes after the product
bit: made earlier, it could turn the product bit into an observation of the
sign of the other endpoint alone.
\end{itemize}
As a result, the only revealed values whose conditional distributions depend on
$h$ are the disclosures and the product bits of old--old hits between the top
two levels (\cref{lem:informative}), and all disclosures can be analyzed in the
same way. The price of step~5 is small: level~$1$ is the level farthest from the
top, where the bias $h$ acts, so these disclosures are cheap in the accounting
of \cref{sec:info}.

\begin{lemma}[Replay]\label{lem:replay}
In the enhanced experiment, $T$ receives the answer $\mathsf H_e\mathsf R_e$ to every
query $e$. Hence the queries of $T$ and its output are exactly those of $T$ run
on the graph $G=\{e:\mathsf H_e\mathsf R_e=1\}$, and
\[
  \Pr_{G\sim\cD_h}[T(G)=1]=\sum_{\mathcal L}\Pr[\text{levels}=\mathcal L]\;
  \Pr\nolimits_h^{(\mathcal L)}[T\text{ outputs }1\text{ in the enhanced experiment}].
\]
\end{lemma}

\begin{proof}
If $\mathsf H_e=0$ the answer is $0=\mathsf H_e\mathsf R_e$; otherwise it is
$\mathsf R_e=\mathsf H_e\mathsf R_e$. The other steps do not affect the answers. The
identity follows from \cref{lem:marginal}.
\end{proof}

In particular, the touched vertices, hits and old--old hits of the enhanced
experiment are exactly those of \cref{sec:hits} for $T$ run on $G$, so
\cref{lem:hits} and \cref{cor:hits} apply to them.

\paragraph{The forest and the posterior distribution of the signs.}
We first record some simple structural properties of the protocol.

\begin{fact}\label{fact:forest}
At every moment of the enhanced experiment:
\begin{enumerate}[label=(\alph*)]
\item the nodes and links form a rooted forest, and every link joins two nodes on
consecutive levels;
\item every child node has a later touch time than its parent;
\item the coefficient of a link between levels $j-1$ and $j$ is $\pm\gamma_j$; it is
$\pm\theta$ unless $j=k$, in which case it is $\pm h$, and we call the link
\emph{terminal};
\item at the end of every query, every node at level $1$ is known.
\end{enumerate}
\end{fact}

\begin{proof}
A link is created only in step~4(ii), and it attaches the node of $c$, created in
step~3 of the same query, as a new child of an existing node; this
gives~(a) and~(c). In step~3, $c$ is touched after $o$, whose node has a touch
time no later than that of $o$; this gives~(b). Part~(d) holds because of step~5.
\end{proof}

The orientation of the forest records the order of discovery, not the order of
levels: a child can lie one level above or one level below its parent, so a
path in the forest may go up and down in level. Since every link changes the
level by exactly one, however, a path from a node at level $i$ to a terminal
link has at least $k-1-i$ links; this is how the levels enter the information
bound of \cref{sec:info}.

\begin{lemma}[Posterior]\label{lem:posterior}
Fix $h\in[0,H]$ and $\mathcal L$, and consider any moment of the enhanced experiment and
any record of positive probability up to that moment. Conditional on the record:
\begin{enumerate}[label=(\alph*)]
\item the signs of the untouched positive-level vertices are independent uniform
signs, independent of the signs of the nodes;
\item the signs $\xi=(\xi_v)_v$ of the nodes have conditional distribution
proportional to
\begin{equation}\label{eq:posterior}
  \prod_{v\ \text{known}}\ind[\xi_v=\sigma_v]\;\prod_{\text{links } c}\bigl(1+\beta_c\,\xi_{\parent(c)}\xi_c\bigr),
\end{equation}
where $\sigma_v$ is the disclosed sign of the known node $v$.
\end{enumerate}
\end{lemma}

\begin{proof}
We argue by induction over the steps of the experiment; initially there are no
nodes, and all signs are independent and uniform. Touching a vertex reveals
nothing, and a newly touched vertex had a uniform sign independent of the
record by~(a); so a new node without links is consistent with~(b). Revealing a
hit bit gives no information about the signs. Consider a product bit $\mathsf Y_e$.
\begin{itemize}
\item If both endpoints were touched before the query, then their nodes are known
after step~2, so the likelihood of $\mathsf Y_e$, namely $\ind[\mathsf Y_e=\xi_x\xi_y]$ or
$\frac12(1+\mathsf Y_e\gamma_j\xi_x\xi_y)$, depends only on known signs, and the
posterior of the hidden signs does not change.
\item Otherwise there is a child $c$, whose sign is, by~(a), uniform and independent
of all other signs given the record so far. In case~(i), the likelihood is
$\ind[\xi_c=\mathsf Y_e\eps_o\xi_{v}]$, where $v$ is the node of $o$; summing over $\xi_c$
shows that $\mathsf Y_e$ is uniform whatever the other signs are, so their posterior
does not change, and $\xi_c$ becomes the known multiple $\mathsf Y_e\eps_o$ of $\xi_v$.
In case~(ii), the likelihood is $\frac12(1+\mathsf Y_e\gamma_j\xi_c\xi_o)=
\frac12(1+\beta_c\xi_v\xi_c)$, which adds the factor for the new link
to~\eqref{eq:posterior}.
\end{itemize}
A retention bit has a conditional distribution that depends only on the product
bit (for interacting pairs) or, for a non-interacting pair, on the levels and
on the sign of a level-$1$ endpoint, if there is one; such an endpoint belongs to
a known node at this point by \cref{fact:forest}(d) and step~5. So retention bits
do not change the posterior of the hidden signs. Finally, a disclosure of $x$ has
likelihood $\ind[\xi_x=\sigma_x]$, which adds a factor to~\eqref{eq:posterior}. Part~(a)
is preserved because the sign of an untouched vertex never enters a likelihood.
\end{proof}

\begin{lemma}[Informative observations]\label{lem:informative}
Each revealed value has, given the record so far, a conditional distribution
whose support does not depend on $h\in[0,H]$. This distribution does not depend
on $h$ at all, except in the following two cases:
\begin{enumerate}[label=(\alph*)]
\item disclosures;
\item product bits of hits whose endpoints were both touched before the query and
lie at levels $k-1$ and $k$ (\emph{terminal old--old products}). Such a bit equals
$\xi_x\xi_y$, which is determined by the record, with probability $(1+h)/2$; its
conditional score has absolute value at most $1/(1-h)\le2$, and its
conditional Fisher information is at most $4$.
\end{enumerate}
\end{lemma}

\begin{proof}
Hit bits are Bernoulli($p$). A product bit with a child is uniform, as shown in
the proof of \cref{lem:posterior}. A product bit between two old endpoints depends
on their known signs and on $\gamma_j$, which equals $h$ only when the levels are
$k-1$ and $k$; this is~(b), and the score bound follows from
$\partial_h\ln\frac{1\pm h}{2}=\pm\frac1{1\pm h}$ and $h\le H\le1/2$. Retention bits
depend on product bits or known signs through the factors $c_i$, $1$, $2a$, $0$,
or $W_{\tau\nu}$ for non-interacting pairs, which involves only $c_0$, $a$ and $\theta$
(recall $k\ge2$). Finally, both outcomes of a disclosure have positive probability,
since all factors in~\eqref{eq:posterior} are positive.
\end{proof}

Let $\cX$ be the set of disclosed nodes. For $x\in\cX$ let $\cI_x$ be the
conditional Fisher information of the disclosure of $x$, given the record before
it, and let $O_{\mathrm{term}}$ be the number of terminal old--old products. By the
chain rule (\cref{lem:chain}) and \cref{lem:informative},
\begin{equation}\label{eq:info-accounting}
  \cI^{(\mathcal L)}(h)\le\E_h^{(\mathcal L)}\Bigl[\sum_{x\in\cX}\cI_x\Bigr]+4\,\E_h^{(\mathcal L)}[O_{\mathrm{term}}].
\end{equation}

%=============================================================================
\section{Bounding the information}\label{sec:info}
%=============================================================================

In this section we bound the right-hand side of~\eqref{eq:info-accounting} and
prove \cref{prop:indist}. Fix $h\in[0,H]$ and a level assignment $\mathcal L$. Only
terminal links depend on $h$, and a disclosure can be informative for two
reasons: its hidden path may itself contain terminal links, or observations in
other branches may already have made the subtree fields along the path sensitive to $h$.
We pay for the first reason through the loads, and for the second through a
potential function that decreases whenever accumulated sensitivity is used.
Recall $\rho=L\theta$ and let $\omega=L\rho=L^{12}s$. For large $n$, $\rho<\omega<1$ and
$2\theta\le1/L$ by~\ref{P2}.

\paragraph{Plan of the section.} By~\eqref{eq:info-accounting}, it suffices to
bound the expected total conditional Fisher information of the disclosures and
the expected number of terminal old--old products. To each disclosure we assign
an \emph{energy}, determined by the record before it, with two parts: the first
measures the sensitivity to $h$ that earlier observations have accumulated along
the hidden path, and the second accounts for the terminal links on the path.
\Cref{lem:one} bounds the information of a disclosure by a constant times its
energy. The first part of the energy is the delicate one, since disclosures in
many different branches may all contribute to the sensitivity of a common
ancestor; a potential function (\cref{lem:potential}) shows that, in expectation
over the whole experiment, the first parts are paid for by the second parts.
Finally, \cref{lem:loads,lem:counting} bound the second parts by counting the
disclosures, with weights that grow with the level. Altogether,
$H^2\,\overline{\cI}(h)$ is at most a constant times $p^2q\,L^{24k-2}/s^3$, which
is at most a constant times $1/L^2$ for our budget $q$.

\paragraph{Subtree fields and their sensitivities.}
Fix a moment of the experiment and the record up to it. For a hidden node $v$,
let $\mathcal T(v)$ be the set of nodes of the subtree rooted at $v$, and define the
\emph{subtree weights}
\[
  \Psi_v^\sigma=\sum_\xi\ \prod_{c\in\mathcal T(v)\setminus\{v\}}\bigl(1+\beta_c\,\xi_{\parent(c)}\xi_c\bigr)
  \qquad(\sigma=\pm),
\]
where the sum is over the assignments $\xi$ of signs to the hidden nodes of
$\mathcal T(v)$ with $\xi_v=\sigma$, and known nodes have their disclosed signs. These are
positive. The \emph{subtree field} of $v$ is $\ell_v=\frac12\ln(\Psi_v^+/\Psi_v^-)$; it is the field (in the sense of \cref{sec:signs}) that $\xi_v$ would have if only the subtree of $v$ were present. For a
non-root node $v$ let $b_v=\artanh\beta_v$, and let $\chi_v=1$ if the link from $v$
to its parent is terminal and $\chi_v=0$ otherwise; for a root, $b_v=\chi_v=0$. For
a fixed record, all these quantities are differentiable functions of $h$; we
write $\dot\ell_v=\partial_h\ell_v$ and $\dot b_v=\partial_hb_v$ for their derivatives
\emph{at a fixed record}. We call $\dot\ell_v$ the \emph{sensitivity} of $v$.

\begin{lemma}[Subtree fields]\label{lem:fields}
\begin{enumerate}[label=(\alph*)]
\item Conditional on the record and on $\xi_{\parent(v)}=\sigma$, the sign of a hidden
non-root node $v$ has field $\ell_v+\sigma b_v$. Conditional on the record, a hidden
root $v$ has field $\ell_v$.
\item For $h\in[0,H]$, $|b_v|\le2\theta$ and $|\dot b_v|\le2\chi_v$.
\item Creating a node (in step~3 or~4(ii)) does not change the subtree field of any
existing node, as a function of $h$; a new node has subtree field identically $0$.
\item Revealed values other than disclosures do not change any subtree field.
\item Let $x$ be a hidden node with hidden path $x=v_0,v_1,\dots,v_m$. Disclosing
$\xi_x=y$ changes the subtree fields of $v_1,\dots,v_m$ and of no other hidden node;
the subtree field of $v_j$ increases by
\[
  u_j=\frac12\ln\frac{P^+_j(y)}{P^-_j(y)},\qquad
  P^\sigma_j(y)=\Pr\bigl[\xi_x=y\bigm|\text{record},\ \xi_{v_j}=\sigma\bigr].
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:posterior}, the posterior is a product of link factors over the
forest. Conditioning on $\xi_{\parent(v)}=\sigma$ makes the signs in $\mathcal T(v)$
independent of all other signs, with joint distribution proportional to
$(1+\beta_v\sigma\xi_v)$ times the link factors inside $\mathcal T(v)$. Summing over the
nodes of $\mathcal T(v)\setminus\{v\}$ leaves a distribution of $\xi_v$ proportional to
$(1+\beta_v\sigma\xi_v)\Psi_v^{\xi_v}\propto\exp\bigl(\xi_v(\ell_v+\sigma b_v)\bigr)$,
by~\eqref{eq:link-exp}. For a root there is no incoming link.
(b) We have $|\beta_v|\le\theta\le1/2$, and $\beta_v$ is either constant or $\pm h$, the
latter exactly when the link is terminal; apply \cref{fact:calc}(a).
(c) A new root forms a separate tree. For a new leaf $c$ attached to $w$, the
factor of $c$ in $\Psi_{w'}^\sigma$, for $w'=w$ or an ancestor of $w$, is
$\sum_{\xi_c}(1+\beta_c\xi_w\xi_c)=2$ for both values of $\xi_w$; so all these weights are
doubled and the subtree fields do not change. The new node has $\Psi^+=\Psi^-=1$.
(d) By the proof of \cref{lem:posterior}, the only other changes of the forest
are the creation of nodes and links, covered by~(c), and the addition of a
vertex to an existing node, which does not change any weight.
(e) If $x\in\mathcal T(v)$, disclosing $\xi_x=y$ multiplies $\Psi_v^\sigma$ by
$\Pr[\xi_x=y\mid\text{record},\xi_v=\sigma]$, because conditioning on $\xi_v$ separates
$\mathcal T(v)$ from the rest of the forest. If the path from $x$ to $v$ contains a known
node, this probability does not depend on $\sigma$, and $\ell_v$ does not change; this
is the case for all ancestors of $x$ beyond $v_m$. If $x\notin\mathcal T(v)$, then
$\Psi_v^\pm$ does not change. For $v=v_j$ the subtree field increases by $u_j$.
\end{proof}

Just before a disclosure of $x$, with hidden path $v_0,\dots,v_m$, define the
\emph{energies}
\begin{equation}\label{eq:energies}
  \cD_x=\sum_{j=0}^m\rho^{2j}\,\dot\ell_{v_j}^{\,2},\qquad
  \cJ_x=L^2\sum_{j=0}^m\rho^{2j}\chi_{v_j},\qquad
  \cE_x=\cD_x+\cJ_x .
\end{equation}
The energy $\cD_x$ records the sensitivity that has already accumulated along the
path, and $\cJ_x$ records the terminal links on the path, with a factor $L^2$ of
slack. Both are determined by the record before the disclosure. Note that
$\rho^j|\dot\ell_{v_j}|\le\sqrt{\cE_x}$, and that $\chi_{v_j}=1$ implies
$L\rho^j\le\sqrt{\cE_x}$.

\paragraph{An example.} The following situation shows why the energy needs its
first part. Let $k=2$, so that the links between levels $1$ and $2$ are terminal.
Suppose that a hidden root $v$ at level $2$ has acquired $m$ children at level
$1$, with $m\rho^2<1$, through noisy products (links of strength $\pm h$), and
that the children have been disclosed in step~5. Then the subtree field of $v$
is $\ell_v=S\artanh h$, where $S$ is a sum of $m$ signs determined by the record;
at $h=0$ its sensitivity is $\dot\ell_v=S$. If $v$ is now disclosed, for
instance in step~2 of a later query, this disclosure has conditional Fisher
information $S^2$ at $h=0$, although its hidden path, which consists of $v$
alone, contains no terminal link, so that $\cJ_v=0$; the first part
$\cD_v=S^2$ of the energy accounts for it. For a fixed schedule of queries, $S$
is a sum of $m$ independent uniform signs at $h=0$, so that $\E S^2=m$, which is
paid for by the terminal parts $\cJ=L^2$ of the $m$ disclosures of the
children. However, $S^2$ can be as large as $m^2$. This is why the potential
argument works with expectations, and why it needs the bound of
\cref{lem:one}(c) on the \emph{mean} change of the sensitivity.

\paragraph{One disclosure.}
The next lemma bounds the score of a single disclosure, and the changes that it
causes in the sensitivities along its hidden path, in terms of the energy
$\cE_x$.

\begin{lemma}[One disclosure]\label{lem:one}
Suppose $L\ge4$ and $2\theta\le1/L$. Let $x$ be a hidden node with hidden path
$v_0,\dots,v_m$, and write $\cE=\cE_x$. For each outcome $y=\pm$:
\begin{enumerate}[label=(\alph*)]
\item $\bigl|\partial_h\ln\Pr[\xi_x=y\mid\text{record}]\bigr|\le8\sqrt{\cE}$; consequently
$\cI_x\le64\,\cE$;
\item for $1\le j\le m$, the change $\Delta_j$ of the sensitivity $\dot\ell_{v_j}$
caused by the disclosure satisfies $|\Delta_j|\le8(2/L)^j\sqrt{\cE}$;
\item for $1\le j\le m$, the mean change satisfies
$\bigl|\E[\Delta_j\mid\text{record}]\bigr|\le64(2\theta)^j\sqrt{\cE}$, where the
expectation is over the outcome $y$.
\end{enumerate}
\end{lemma}

The mean change in~(c) is far smaller than the possible change in~(b), by a
factor $(L\theta)^j=\rho^j$. This is what allows many disclosures below the same
ancestor without letting its sensitivity grow systematically
(\cref{lem:potential}).

\begin{proof}
Fix the outcome $y$ and write $P^\sigma_j=P^\sigma_j(y)$ for $0\le j\le m$; thus
$P^\sigma_0=\ind[\sigma=y]$. For $w\in\R$ let
\[
  g_j(w)=\ln\frac{e^wP^+_j+e^{-w}P^-_j}{e^w+e^{-w}}
\]
be the log-probability of the outcome when $v_j$ has field $w$.

\emph{Step 1: recursion.} By \cref{lem:fields}(a), conditional on
$\xi_{v_{j+1}}=\sigma$ the sign of $v_j$ has field $\ell_{v_j}+\sigma b_{v_j}$, and given
$\xi_{v_j}$ the disclosed sign does not depend on $\xi_{v_{j+1}}$. Hence, for
$0\le j<m$,
\begin{equation}\label{eq:recursion}
  \ln P^\sigma_{j+1}=g_j\bigl(\ell_{v_j}+\sigma b_{v_j}\bigr),
\end{equation}
and likewise $\ln\Pr[\xi_x=y\mid\text{record}]=g_m(w^*)$, where
$w^*=\ell_{v_m}+\sigma^*b_{v_m}$ if the parent of $v_m$ is known with sign $\sigma^*$,
and $w^*=\ell_{v_m}$ if $v_m$ is a root.

\emph{Step 2: influence of a boundary sign.} For $j\ge1$ let $u_j$ be as in
\cref{lem:fields}(e). Direct differentiation gives
\begin{alignat*}{2}
  g_0'(w)&=y-\tanh w,&\qquad g_j'(w)&=\tanh(w+u_j)-\tanh w,\\
  g_0''(w)&=-\sech^2w,&\qquad g_j''(w)&=\sech^2(w+u_j)-\sech^2w,
\end{alignat*}
so by \cref{fact:calc}(b), $|g_0'|\le2$, $|g_0''|\le1$, and $|g_j'|,|g_j''|\le|u_j|$ for
$j\ge1$. By~\eqref{eq:recursion},
$u_{j+1}=\frac12\bigl(g_j(\ell_{v_j}+b_{v_j})-g_j(\ell_{v_j}-b_{v_j})\bigr)$, so
$|u_{j+1}|\le|b_{v_j}|\sup|g_j'|\le2\theta\sup|g_j'|$. By induction, with
$a_j=2(2\theta)^j$,
\begin{equation}\label{eq:aj}
  \sup|g_j'|\le a_j,\qquad\sup|g_j''|\le a_j,\qquad|u_j|\le a_j\ (j\ge1).
\end{equation}

\emph{Step 3: scores.} For $j\ge1$ let $s^\sigma_j=\partial_h\ln P^\sigma_j$ (both
$P^\pm_j$ are positive for $j\ge1$). For $j=0$, the probabilities
$P^\sigma_0\in\{0,1\}$ do not depend on $h$, and we set $s^\sigma_0=0$ by convention;
note that $\partial_hg_0(w)=0$ at fixed $w$. Let $K_j=\max_\sigma|s^\sigma_j|$. At fixed $w$, $\partial_hg_j(w)=\zeta_j(w)s^+_j+(1-\zeta_j(w))s^-_j$
with $\zeta_j(w)=e^wP^+_j/(e^wP^+_j+e^{-w}P^-_j)\in[0,1]$, a weighted average of the two
scores; hence $|\partial_hg_j(w)|\le K_j$. Differentiating~\eqref{eq:recursion},
with $w_\sigma=\ell_{v_j}+\sigma b_{v_j}$,
\begin{equation}\label{eq:score-rec}
  s^\sigma_{j+1}=(\partial_hg_j)(w_\sigma)+g_j'(w_\sigma)\bigl(\dot\ell_{v_j}+\sigma\dot b_{v_j}\bigr),
\end{equation}
so that $K_{j+1}\le K_j+a_j(|\dot\ell_{v_j}|+2\chi_{v_j})$, using
\cref{lem:fields}(b); the same bound with $j=m$ holds for the actual score
$\partial_hg_m(w^*)$. Now $|\dot\ell_{v_j}|\le\rho^{-j}\sqrt{\cE}$ and
$\chi_{v_j}\le\rho^{-j}\sqrt{\cE}/L$, and $a_j\rho^{-j}=2(2/L)^j$; therefore
\begin{equation}\label{eq:increment}
  a_j\bigl(|\dot\ell_{v_j}|+2\chi_{v_j}\bigr)\le2(2/L)^j(1+2/L)\sqrt{\cE}\le3(2/L)^j\sqrt{\cE}.
\end{equation}
Summing over $j\ge0$ and using $2/L\le1/2$, the actual score and all $K_j$ are at
most $6\sqrt{\cE}$. This proves~(a).

\emph{Step 4: change of sensitivity.} By \cref{lem:fields}(e), $\Delta_j=\dot u_j$.
Differentiating $u_{j+1}=\frac12(g_j(w_+)-g_j(w_-))$ gives three terms:
\[
  \dot u_{j+1}=\tfrac12\bigl[(\partial_hg_j)(w_+)-(\partial_hg_j)(w_-)\bigr]
  +\tfrac12\bigl[g_j'(w_+)-g_j'(w_-)\bigr]\dot\ell_{v_j}
  +\tfrac12\bigl[g_j'(w_+)+g_j'(w_-)\bigr]\dot b_{v_j}.
\]
In the first term, $(\partial_hg_j)(w)=s^-_j+\zeta_j(w)(s^+_j-s^-_j)$, where
$\zeta_j(w)=e^{w+u_j}/(e^{w+u_j}+e^{-w-u_j})$ is $\frac12$-Lipschitz in $w$; since
$|w_+-w_-|=2|b_{v_j}|$ and $s^+_j-s^-_j=2\dot u_j$, the first term is at most
$|b_{v_j}||\dot u_j|\le2\theta|\Delta_j|$ (it vanishes for $j=0$, and we set
$\Delta_0=0$). The second term is at most $a_j|b_{v_j}||\dot\ell_{v_j}|\le
2\theta a_j|\dot\ell_{v_j}|$, and the third at most $2a_j\chi_{v_j}$. As
in~\eqref{eq:increment},
\[
  |\Delta_{j+1}|\le2\theta|\Delta_j|+2(2/L)^j\bigl(2\theta+2/L\bigr)\sqrt{\cE}
  \le\frac1L|\Delta_j|+\frac6L\Bigl(\frac2L\Bigr)^j\sqrt{\cE}.
\]
By induction from $\Delta_0=0$, $|\Delta_j|\le6(2/L)^j\sqrt{\cE}$, which proves~(b).

\emph{Step 5: mean change.} Fix $1\le j\le m$. Let $P_\pm=P^\pm_j(\cdot)$ be the two
conditional distributions of the outcome given $\xi_{v_j}=\pm$, and let $P_*$ be its
actual distribution given the record. Then $P_*=\zeta P_++(1-\zeta)P_-$, where
$\zeta=\Pr[\xi_{v_j}=+\mid\text{record}]$. By Step~4, $\Delta_j(y)=\frac12(s^+_j(y)-s^-_j(y))$,
where $s^\pm_j$ is the score of $P_\pm$. Each score has mean zero under its \emph{own}
distribution (\cref{lem:fisher-test}(a)), so
\[
  2\,\E[\Delta_j\mid\text{record}]=\sum_yP_*(y)\bigl(s^+_j(y)-s^-_j(y)\bigr)
  =\sum_y\bigl(P_-(y)-P_+(y)\bigr)\bigl((1-\zeta)s^+_j(y)+\zeta\,s^-_j(y)\bigr).
\]
Since $P_+(y)/P_-(y)=e^{2u_j(y)}$, we have
$|P_+(y)-P_-(y)|\le e^{2|u_j(y)|}-1\le4|u_j(y)|\le8(2\theta)^j$ by~\eqref{eq:aj} and
\cref{fact:calc}(e), and $|s^\pm_j|\le K_j\le6\sqrt{\cE}$ by Step~3. Summing over the
two outcomes gives $2|\E[\Delta_j\mid\text{record}]|\le2\cdot8(2\theta)^j\cdot6\sqrt{\cE}$, so
$|\E[\Delta_j\mid\text{record}]|\le48(2\theta)^j\sqrt{\cE}$, which proves~(c). Note
that no derivative of the mixture weight $\zeta$ was needed.
\end{proof}

\paragraph{Loads.}
The extra-disclosure rule keeps all loads bounded, and it does not cause too
many extra disclosures. To count disclosures, we give a disclosure at level $i$
the weight $\omega^{-2i}$, which increases with the level: by
\cref{lem:counting}(a) below, $\omega^{2(k-1)}\cdot\omega^{-2i}=\omega^{2(k-1-i)}$
bounds the energy $\cJ_x$ of a disclosure $x$ at level $i$ up to a factor $2L^2$,
because the hidden path of $x$ needs at least $k-1-i$ links to reach a terminal
link.

\begin{lemma}[Loads]\label{lem:loads}
Suppose $\rho<1$, $\omega<1$ and $L\ge2$.
\begin{enumerate}[label=(\alph*)]
\item Whenever a node $x$ is disclosed, every node $v_1,\dots,v_m$ on its hidden path
above $x$ has load less than $1$ before the disclosure, and hence less than
$1+\rho^2<2$ after it. In particular every hidden node always has load less than
$2$.
\item Let $\cX_{\mathrm{ord}}\subseteq\cX$ be the set of ordinary disclosures, and for a node
$x$ let $\mathrm{wt}(x)=\omega^{-2\lev(x)}$. Then
$\sum_{x\in\cX}\mathrm{wt}(x)\le2\sum_{x\in\cX_{\mathrm{ord}}}\mathrm{wt}(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An ordinary disclosure happens only when the extra-disclosure rule has
finished, so at that moment no hidden node has load at least $1$. An extra
disclosure discloses the earliest-touched node of load at least $1$; by
\cref{fact:forest}(b), every strict ancestor of $x$ was touched earlier, so it has
load less than $1$. Each disclosure adds at most $\rho^2$ to any load. Loads change
only through disclosures, so a hidden node with load at least $1$ is never again
on the hidden path of a disclosure before it is itself disclosed.

(b) Consider the \emph{weighted load} $\sum_v\mathrm{wt}(v)m_v$. A disclosure of $x$ increases
it by
\[
  \sum_{j=1}^m\mathrm{wt}(v_j)\rho^{2j}\le\mathrm{wt}(x)\sum_{j\ge1}\omega^{-2j}\rho^{2j}
  =\mathrm{wt}(x)\sum_{j\ge1}L^{-2j}=\frac{\mathrm{wt}(x)}{L^2-1},
\]
because $\lev(v_j)\le\lev(x)+j$ (\cref{fact:forest}(a)) and $\omega<1$. An extra
disclosure of $x$ happens when $m_x\ge1$, so its weight is at most $\mathrm{wt}(x)m_x$. Each
node is disclosed at most once and loads never decrease, so the total weight of
the extra disclosures is at most the total weighted load ever created, which is at
most $(L^2-1)^{-1}\sum_{x\in\cX}\mathrm{wt}(x)$. Hence
\[
  \Bigl(1-\frac1{L^2-1}\Bigr)\sum_{x\in\cX}\mathrm{wt}(x)\le\sum_{x\in\cX_{\mathrm{ord}}}\mathrm{wt}(x),
\]
and $1-1/(L^2-1)\ge1/2$ for $L\ge2$.
\end{proof}

\paragraph{A potential for reused information.}
Define the \emph{potential}
\[
  \Phi=\sum_{v\ \text{hidden}}(3-m_v)\,\dot\ell_v^{\,2}.
\]

\begin{lemma}[Potential]\label{lem:potential}
Suppose $L\ge4$, $2\theta\le1/L$, $\rho<1$ and $\omega<1$.
\begin{enumerate}[label=(\alph*)]
\item $\Phi\ge0$ at all times, and $\Phi=0$ at the start.
\item Revealed values other than disclosures do not change $\Phi$.
\item At a disclosure of $x$, $\E[\Phi_{\mathrm{after}}-\Phi_{\mathrm{before}}\mid\text{record}]
\le-\cD_x+\frac{1920}{L}\,\cE_x$.
\end{enumerate}
Consequently, if $L\ge3840$, then
$\E^{(\mathcal L)}_h\bigl[\sum_{x\in\cX}\cE_x\bigr]\le2\,\E^{(\mathcal L)}_h\bigl[\sum_{x\in\cX}\cJ_x\bigr]$.
\end{lemma}

\begin{proof}
(a) Loads are less than $2$ (\cref{lem:loads}), so the coefficients $3-m_v$ are
positive. (b) Loads change only at disclosures, and by \cref{lem:fields}(c),(d)
no other revealed value changes a subtree field, while new nodes have subtree field identically
$0$ and hence sensitivity $0$.

(c) Let $v_0=x,v_1,\dots,v_m$ be the hidden path, and let $m'_{v_j}=m_{v_j}+\rho^{2j}$ be
the loads after the disclosure. By \cref{lem:fields}(e), only the terms of
$v_0,\dots,v_m$ change, and
\[
  \Phi_{\mathrm{after}}-\Phi_{\mathrm{before}}
  =-(3-m_x)\dot\ell_x^{\,2}-\sum_{j=1}^m\rho^{2j}\dot\ell_{v_j}^{\,2}
  +\sum_{j=1}^m(3-m'_{v_j})\Bigl[\bigl(\dot\ell_{v_j}+\Delta_j\bigr)^2-\dot\ell_{v_j}^{\,2}\Bigr].
\]
The first two terms are at most $-\cD_x$, since $3-m_x\ge1$. In the last sum the
coefficients lie in $[0,3]$ by \cref{lem:loads}(a) and are determined by the
record. By \cref{lem:one}(b),(c) and $|\dot\ell_{v_j}|\le\rho^{-j}\sqrt{\cE_x}$,
\[
  \E\Bigl[\bigl(\dot\ell_{v_j}+\Delta_j\bigr)^2-\dot\ell_{v_j}^{\,2}\Bigm|\text{record}\Bigr]
  =2\dot\ell_{v_j}\E[\Delta_j\mid\text{record}]+\E[\Delta_j^2\mid\text{record}]
  \le\bigl(128(2\theta/\rho)^j+64(2/L)^{2j}\bigr)\cE_x .
\]
Since $2\theta/\rho=2/L\le1/2$, we have $\sum_{j\ge1}(2/L)^j\le4/L$ and
$\sum_{j\ge1}(2/L)^{2j}\le4/(3L)$; multiplying by $3$ and summing over $j$ gives the
bound $3(512/L+256/(3L))\cE_x\le1920\,\cE_x/L$.

For the consequence, let $\eps=1920/L\le1/2$. The number of disclosures is at most
the number of nodes, which is finite. Summing~(c) over all disclosures and
using~(a) and~(b),
\[
  0\le\E\,\Phi_{\mathrm{end}}\le\E\sum_{x\in\cX}\bigl(-\cD_x+\eps\,\cE_x\bigr),
\]
so $(1-\eps)\E\sum\cD_x\le\eps\,\E\sum\cJ_x$, which gives
$\E\sum\cE_x\le\E\sum\cJ_x/(1-\eps)\le2\E\sum\cJ_x$.
\end{proof}

The role of the potential can be described as follows. A disclosure below a
node $v$ may change the sensitivity $\dot\ell_v$, and a later disclosure through
$v$ can then convert this accumulated sensitivity into information. The
potential keeps an account of the accumulated sensitivities. On the one hand, a
disclosure that uses the sensitivities along its path (through the term
$\cD_x$) pays for them: removing $x$ and increasing the loads of its ancestors
lowers the potential by at least $\cD_x$. On the other hand, the changes of the
sensitivities caused by the disclosure raise the potential by the cross term
$2\dot\ell_{v_j}\E[\Delta_j]$ and the second-order term $\E[\Delta_j^2]$. By
\cref{lem:one}(c) the mean change $\E[\Delta_j]$ is so small that the cross term
is controlled even though $\dot\ell_{v_j}$ may be as large as $\rho^{-j}\sqrt{\cE_x}$,
and by \cref{lem:one}(b) the second-order term is small as well; together they
amount to at most $1920\,\cE_x/L$. The loads guarantee that a node cannot be used
too often before it is disclosed, so that the coefficients $3-m_v$ remain
positive.

\paragraph{Counting disclosures.}
Finally, we bound the energies $\cJ_x$, and we count the ordinary disclosures and
the terminal old--old products.

\begin{lemma}[Counting]\label{lem:counting}
For all sufficiently large $n$:
\begin{enumerate}[label=(\alph*)]
\item for every disclosure $x$, $\cJ_x\le2L^2\omega^{2(k-1)}\mathrm{wt}(x)$;
\item $\E_h\bigl[\sum_{x\in\cX_{\mathrm{ord}}}\mathrm{wt}(x)\bigr]\le50\,pq/s$;
\item $\E_h[O_{\mathrm{term}}]\le16\,pq\,\omega^{2(k-1)}$.
\end{enumerate}
Here $\E_h$ denotes the expectation over the world, including the levels.
\end{lemma}

\begin{proof}
(a) If $\chi_{v_j}=1$, then the link from $v_j$ to its parent is terminal, so
$\lev(v_j)\ge k-1$; and $\lev(v_j)\le\lev(x)+j$ by \cref{fact:forest}(a). Hence
$j\ge k-1-\lev(x)$, and since $\omega<1$,
$\rho^{2j}=L^{-2j}\omega^{2j}\le L^{-2j}\omega^{2(k-1-\lev(x))}$. Summing,
$\cJ_x\le L^2\omega^{2(k-1)}\mathrm{wt}(x)\sum_{j\ge0}L^{-2j}\le2L^2\omega^{2(k-1)}\mathrm{wt}(x)$.

(b) Ordinary disclosures occur in step~5, at most once for each touched vertex at
level $1$, with weight $\omega^{-2}$, and in step~2, at most twice for each old--old
hit between interacting levels $i$ and $j$, with total weight at most
$\omega^{-2i}+\omega^{-2j}$. By \cref{cor:hits}, using $p\cdot pq=r\le1$ and
$z_i=s^i$,
\[
  \E_h\Bigl[\sum_{\cX_{\mathrm{ord}}}\mathrm{wt}\Bigr]\le\frac{2pq\,z_1}{\omega^2}
  +\sum_{\{i,j\}}\bigl(\omega^{-2i}+\omega^{-2j}\bigr)\,8p\,(pqz_i)(pqz_j)
  \le\frac{2pq}{L^{24}s}+8pq\sum_{\{i,j\}}\bigl(\omega^{-2i}+\omega^{-2j}\bigr)s^{i+j},
\]
where the sum is over unordered pairs of interacting levels. A term
$\omega^{-2i}s^{i+j}$ with $|i-j|\le1$ equals $(s/\omega)^{2i}s^{j-i}\le L^{-24i}/s$, and
each level $i$ contributes at most four such terms; so the last sum is at most
$\frac4s\sum_{i\ge1}L^{-24i}\le\frac6s$, and the bound is at most $50pq/s$.

(c) By \cref{cor:hits},
$\E_hO_{\mathrm{term}}\le8p(pqz_{k-1})(pqz_k)\le8pq\,s^{2k-1}\le16\,pq\,\omega^{2(k-1)}$,
as $s\le\omega$.
\end{proof}

\begin{proof}[Proof of \cref{prop:indist}]
Let $n$ be large enough that $L\ge3840$, $2\theta\le1/L$, $\rho<\omega<1$, and the
preceding lemmas apply. By \cref{fact:norepeat} we may assume that $T$ has no
repeated queries. Fix $h\in[0,H]$. Averaging~\eqref{eq:info-accounting} over the
levels and applying \cref{lem:one}(a), \cref{lem:potential},
\cref{lem:counting}(a), \cref{lem:loads}(b) and \cref{lem:counting}(b),(c) in turn,
\begin{align*}
  \overline{\cI}(h)
  &\le64\,\E_h\Bigl[\sum_{x\in\cX}\cE_x\Bigr]+4\,\E_h[O_{\mathrm{term}}]
   \le128\,\E_h\Bigl[\sum_{x\in\cX}\cJ_x\Bigr]+4\,\E_h[O_{\mathrm{term}}]\\
  &\le256\,L^2\omega^{2(k-1)}\,\E_h\Bigl[\sum_{x\in\cX}\mathrm{wt}(x)\Bigr]+4\,\E_h[O_{\mathrm{term}}]
   \le512\,L^2\omega^{2(k-1)}\cdot50\,\frac{pq}{s}+64\,pq\,\omega^{2(k-1)}\\
  &\le26000\,\Lambda,\qquad\text{where }\Lambda=L^2\,\frac{pq}{s}\,\omega^{2(k-1)} .
\end{align*}
By the definition~\eqref{eq:budget} of $q$, $pq\le p^{-1}s^3L^{-24k}$, so
\[
  H^2\Lambda=L^{20}s^{2k}\cdot L^2\frac{pq}{s}\cdot L^{24(k-1)}s^{2(k-1)}
  \le L^{24k-2}s^{4k-3}\cdot p^{-1}s^3L^{-24k}=\frac{s^{4k}}{pL^2}=\frac1{L^2},
\]
using $s^{4k}=p$ from~\ref{P1}. By \cref{lem:replay} and
\cref{lem:fisher-test}(c),
\[
  \bigl|\Pr_{\cD_H}[T(G)=1]-\Pr_{\cD_0}[T(G)=1]\bigr|
  \le\frac H2\sup_{0\le h\le H}\sqrt{\overline{\cI}(h)}
  \le\frac12\sqrt{26000\,H^2\Lambda}\le\frac{81}{L}\le\frac{100}{L}.
  \qedhere
\]
\end{proof}

%=============================================================================
\section{The mean and the existential targets}\label{sec:targets}
%=============================================================================

\paragraph{The mean of the greedy set.}
The lower bound for the mean target follows by applying the separation
proposition to orders that do not depend on the graph.

\begin{proof}[Proof of \cref{cor:mean-intro}]
Let $\pi$ be a uniformly random order, independent of the graph. For each fixed
order, the tree of depth $0$ that outputs it satisfies \cref{prop:separation}.
Consider the null distribution, and let $F(G)$ be the fraction of orders $\pi$ with
$p\,\MG(\pi)>77kL^3$. Averaging \cref{prop:separation} over $\pi$ gives
$\E_{G\sim\cD_0}F(G)\le4n^{-16}$, so by Markov's inequality $F(G)\le n^{-2}$ except
with probability $4n^{-14}$; also $G\in\cG_n$ except with probability $4n^{-16}$. If
$G\in\cG_n$ and $F(G)\le n^{-2}$, then, as $\MG(\pi)\le n$ for every order,
\[
  p\,\Mbar(G)\le77kL^3+pn\cdot n^{-2}\le78kL^3 .
\]
Similarly, under $\cD_H$, except with probability $4n^{-16}+4n^{-14}$, we have
$G\in\cG_n$ and $p\,\Mbar(G)\ge(1-n^{-2})L^5\ge L^5/2$. Since $\Mbar(G)$ does not depend
on the output, condition~\ref{it:tp-sep} of \cref{lem:twopoint} holds for the mean
target with $\kappa=L^4/p$ and $\eps=n^{-12}$, because $78AkL^3\le L^4<L^5/2$ for large
$n$. Condition~\ref{it:tp-ind} is \cref{prop:indist}, and the rest of the proof is
identical to that of \cref{thm:main}.
\end{proof}

\paragraph{A common answer for the existential target.}
Let $m_*=L/(6pc_k)=n^{2/3}L^7/6$.

\begin{proposition}[A common maximal independent set size]\label{prop:common}
For all $\eps,\delta>0$ and all sufficiently large $n$, for every $k$ in the
range~\eqref{eq:k-range} and every $h\in[0,H]$, with probability at least $1-\delta$
the graph $G\sim\cD_h$ has an MIS $I$ with $(1-\eps)m_*\le|I|\le(1+\eps)m_*$.
Consequently, for every $A>1$, the number $\frac{1+A}{2}m_*$ is, with probability at
least $1-\delta$ under both $\cD_0$ and $\cD_H$, an $A$-estimate of $|I|$ for some MIS
$I$ of $G$.
\end{proposition}

Thus an algorithm that asks no queries at all solves the existential target, with
probability close to $1$, under both distributions used in the proof of
\cref{thm:main}.

\begin{proof}
Let $\mathcal B$ be the set of vertices of type $(k,+)$, the plus vertices of the top
level, and $N=|\mathcal B|$. Then $\E N=\mu_*:=nz_k/2=n^{5/6}/2$, and by the Chernoff
bound $\mu_*/2\le N\le2\mu_*$ with probability $1-o(1)$. Condition on the types,
assuming this. Inside $\mathcal B$ every pair is an edge independently with
probability $b=pc_k=pL^{-6}$, in both distributions.

\emph{A greedy scan of $\mathcal B$.} List $\mathcal B$ as $x_1<\dots<x_N$ and scan it greedily,
ignoring all other vertices. Let $Y_j$ be the number of vertices accepted among
$x_1,\dots,x_j$, and $X=Y_N$. Write $\varrho=1-b$ and $\alpha=\varrho^{-1}-1=b/(1-b)$. Given the
scan of $x_1,\dots,x_j$, the vertex $x_{j+1}$ is accepted with probability
$\varrho^{Y_j}$, so
\[
  \E\bigl[\varrho^{-Y_{j+1}}-\varrho^{-Y_j}\bigm|Y_1,\dots,Y_j\bigr]
  =\varrho^{Y_j}\bigl(\varrho^{-Y_j-1}-\varrho^{-Y_j}\bigr)=\alpha .
\]
Hence $\E\,\varrho^{-X}=1+\alpha N$: the \emph{exponential potential} $\varrho^{-Y_j}$ grows
by exactly $\alpha$ per candidate. (The scan of $\mathcal B$ increments $Y$ with
probability $\varrho^{Y}$, exactly like the approximate counter of
Morris~\cite{Morris78} with base $1/\varrho$, and this identity is the classical
reason why that counter is unbiased.) In the same way, for every integer $m$,
$\E[\varrho^{-\min(Y_{j+1},m)}-\varrho^{-\min(Y_j,m)}\mid Y_1,\dots,Y_j]=\alpha\ind[Y_j<m]$, so
\[
  \varrho^{-m}\ge\E\,\varrho^{-\min(X,m)}=1+\alpha\sum_{j<N}\Pr[Y_j<m]\ge1+\alpha N\Pr[X<m],
\]
using $Y_j\le X$. By Markov's inequality we obtain the two tail bounds
\[
  \Pr[X\ge m]\le(1+\alpha N)\varrho^m,\qquad\Pr[X<m]\le\frac{\varrho^{-m}}{\alpha N}.
\]
Let $0<\eta\le1/4$. We have $b\le\alpha\le2b$, $b\le\ln(1/\varrho)\le b(1+b)$, and
$b\mu_*=e^{L/6}/(2L^6)$. Taking $m=\lceil(1+\eta)L/(6b)\rceil$ in the first bound gives
$\Pr[X\ge m]\le(1+4b\mu_*)e^{-(1+\eta)L/6}\le3e^{-\eta L/6}$; taking
$m=\lfloor(1-\eta)L/(6b)\rfloor$ in the second gives
$\Pr[X<m]\le2e^{(1+b)(1-\eta)L/6}/(b\mu_*)\le5L^6e^{-\eta L/6}$ for large $n$. Both tend to
$0$, so with probability $1-o(1)$,
\[
  (1-\eta)\frac L6-b\ \le\ bX\ \le\ (1+\eta)\frac L6+b .
\]

\emph{Completing the scan.} Let $I$ be the greedy set of the order that lists
$x_1,\dots,x_N$ first and then all other vertices. By \cref{fact:greedy}, $I$ is an
MIS, and $I\cap\mathcal B$ consists of the $X$ vertices accepted above, since every
vertex of $\mathcal B$ is accepted or blocked during the first phase. Assume the event
of \cref{lem:caps}. Since $pX>10L$, the cap~\eqref{eq:cap-min} allows at most
$10L/p$ vertices of type $(k,-)$ in $I$, and~\eqref{eq:cap-mass} allows at most
$12L^3/p$ vertices at each level $i<k$. Therefore
$X\le|I|\le X+(10L+12kL^3)/p$, and multiplying by $b=p/L^6$ and using $k\le L$,
\[
  bX\le b|I|\le bX+10L^{-5}+12kL^{-3}\le bX+22 .
\]
As $bm_*=L/6$, we get $(1-2\eta)m_*\le|I|\le(1+2\eta)m_*$ for large $n$, and taking
$\eta=\min(\eps/2,1/4)$ proves the first statement.

For the second statement take $\eps=(A-1)/(2A)$. Then $|I|\le(1+\eps)m_*\le\frac{1+A}2m_*$
and $\frac{1+A}2m_*=A(1-\eps)m_*\le A|I|$.
\end{proof}

The order used in this proof starts with the plus vertices of the top level,
which an algorithm cannot identify with few queries; this is why
\cref{prop:common} does not contradict \cref{thm:main}. Note also that under
$\cD_0$ the greedy set of a uniformly random order has only $O(kL^3/p)=o(m_*)$
vertices (see the proof of \cref{cor:mean-intro}), so the sizes of the MISs of a
typical graph from $\cD_0$ differ by a factor of at least $L^{4}/O(k)$.

%=============================================================================
\section{Concluding remarks}\label{sec:conclusion}
%=============================================================================

We showed that estimating the size of the greedy set of an order chosen by the
algorithm---the guarantee provided by the known sublinear
algorithms~\cite{MahabadiRTV26,KissK26,MahabadiT26}---requires $n^{4/3-o(1)}$
adjacency queries, even for large constant approximation factors and even
though the algorithm may choose the order after seeing its answers. Several
questions remain open.

\begin{itemize}
\item \emph{The existential target.} Our distributions give no lower bound when the
algorithm only needs to output a number that approximates the size of
\emph{some} MIS (\cref{prop:common}). This weaker guarantee suffices for the
known applications: the reductions from metric Steiner forest
in~\cite{MahabadiRTV26} (for which, in fact, \cite{MahabadiT26} gives a nearly
linear-time algorithm that avoids MIS altogether) and from bicriteria metric
$k$-center in~\cite{KissK26}. Can the existential target be solved with
$n^{4/3-\Omega(1)}$ queries? A lower bound by our method, which compares two
distributions through a threshold on the output, would require distributions
that differ in the sizes of \emph{all} their MISs, not only of those that an
algorithm can identify.
\item \emph{The lower-order factor.} Our bound is $n^{4/3}\exp(-O(\sqrt{\log n\log\log
n}))$. The loss comes from the hierarchy of levels: the budget loses a factor
$s^3=n^{-1/(2k)}$, which is closer to one for more levels, and a factor
$(\ln n)^{24}$ for each level. Is the query complexity
$n^{4/3}(\log n)^{\Theta(1)}$?
\item \emph{The dependence on the accuracy and on $A$.} The algorithms
of~\cite{KissK26,MahabadiT26} achieve accuracy $1+\eps$ with
$\widetilde{O}(n^{4/3}/\eps^2)$ queries, whereas our bound is insensitive to the
accuracy. What is the right dependence on $\eps$? At the other extreme, a larger
approximation factor $A$ can only make the problem easier; on $\cG_n$, for
instance, the number $24n^{2/3}(\ln n)^7$, computed without any queries, is an
$A$-estimate of the size of every MIS for $A=24(\ln n)^7(2+n^{-1/3})$. How does
the query complexity decrease as $A$ grows with $n$?
\item \emph{Techniques.} Two ingredients of our proof may be useful elsewhere: the
analysis of a greedy process in an order chosen by an adversary who has seen part
of the randomness, through drifts computed from the actual state; and the bound
on the Fisher information of adaptive observations of a forest of hidden signs,
using loads and a potential to control repeated use of the same hidden sign.
\end{itemize}

\bibliographystyle{alpha}
\bibliography{greedy-mis-query-lower-bound}

\appendix
\crefalias{section}{appendix}

%=============================================================================
\section{The formal proof}\label{app:lean}
%=============================================================================

The formalization is written in Lean~4 with the Mathlib
library~\cite{deMouraU21,Mathlib20} (Lean version 4.35.0 and Mathlib at tag
\texttt{v4.35.0}, commit \texttt{56a0058}) and consists of
94 modules with about $22{,}000$ lines. It is available at
\url{https://github.com/dj3500/sublinear-mis-lower-bound-lean}; after
installing Lean, one can check the whole development by running
\texttt{lake exe cache get} (which downloads a compiled copy of Mathlib) and
then \texttt{lake build} in the root directory of the repository. All
declarations below are in the
namespace \texttt{GreedyMIS}. The development contains no \texttt{sorry} and no
added axioms; the main theorems depend only on the standard axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{The model.} A graph is a function from the unordered pairs of distinct
vertices of $\mathtt{Fin}\ n$ to $\mathtt{Bool}$. A deterministic algorithm is an
element of an inductive type of finite binary decision trees whose internal nodes
ask a pair and whose leaves carry an output (an order, i.e.\ a permutation of
$\mathtt{Fin}\ n$, and a real estimate). A randomized algorithm
(\texttt{RandomStrategy}) is a family of such trees indexed by an arbitrary
probability space, with the measurability conditions of \cref{def:randomized};
there is no bound on the depth of the trees. The expected cost is the Lebesgue
integral of the cost over the coins. The greedy count is computed by scanning
the list of vertices in the order given by the permutation. The class $\cG_n$ is the
predicate \texttt{Promised}. The statement \texttt{ExpectedLowerBound n A $\delta$ b
target} says that every randomized algorithm whose success probability is at
least $1/2+\delta$ on every promised graph has expected cost greater than $b$ on some
promised graph.

\paragraph{Correspondence.} \Cref{tab:lean} lists the Lean declarations
corresponding to the main results of this paper, and the README file of the
repository maps each section of this paper to the Lean modules that formalize
it. The constants in the statements
of this paper are those proved in the formalization (in a few intermediate steps
the proofs given here obtain slightly better constants, e.g.\ in
\cref{lem:null,lem:one}).

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.69\textwidth}}
\toprule
Result & Lean declaration(s) \\
\midrule
\Cref{thm:main} & \lean{ordered_query_lower_bound}, \lean{ordered_query_lower_bound_explicit}\\
\Cref{cor:mean-intro} & \lean{mean_query_lower_bound}, \lean{mean_query_lower_bound_explicit}\\
\Cref{prop:common} & \lean{eventually_commonMIS_failure_le}, \lean{eventually_commonZeroQuery_succeeds}\\
\Cref{lem:twopoint} & \lean{TestingPair.bounded_impossible}, \lean{lower_bound_of_testing_pair}\\
\Cref{lem:chernoff,lem:azuma} & \lean{Concentration.bernoulli_tail_ge_two_mul_rpow}, \lean{Concentration.maximal_prefix_abs_tail_le}\\
\Cref{lem:fisher-test,lem:chain} & \lean{FiniteLaw.abs_prob_sub_le_of_information}, \lean{FiniteLaw.average_test_sub_le_of_information}, \lean{FiniteLaw.information_joint}\\
\Cref{prop:separation} & \lean{eventually_paper_chosen_order_separation_strong}\\
\Cref{prop:indist} & \lean{Oracle.eventually_fixed_test_bound}, \lean{Oracle.information_le_budget}\\
\Cref{lem:caps}, \cref{cor:promise} & \lean{BlockParameters.worldLaw_prob_not_independentSetCaps_le}, \lean{BlockParameters.promised_of_caps_and_degree}\\
\Cref{lem:hits} & \lean{BlockParameters.worldLaw_prob_adaptive_count_failure}, \lean{BlockParameters.worldLaw_expect_touchedCount_le}, \lean{BlockParameters.worldLaw_expect_touchedCount_mul_le_scaled}, \lean{BlockParameters.worldLaw_expect_oldHitCount_le}\\
\Cref{lem:accept,lem:discrepancy} & \lean{World.scanActual_touched_bound}, \lean{World.scanActual_untouched}, \lean{ScanErrorData.paper_probability_budget}\\
\Cref{lem:drift} & \lean{Concentration.maximal_drift_error_tail_le_paper}, \lean{World.hasScanPrefixErrors_of_fluctuations}\\
\Cref{lem:cancel} & \lean{ScanLevel.gapDrift_eq_power}\\
\Cref{lem:null} & \lean{PaperScanScales.null_scaled_count}\\
\Cref{lem:passage} & \lean{scan_alternative_two_sided}, \lean{PaperScanScales.alternative_passage}\\
\Cref{lem:marginal,lem:replay} & \lean{BlockParameters.oracleWorldLaw_forget}, \lean{Oracle.run_enhance}\\
\Cref{lem:posterior,lem:informative} & \lean{Oracle.Operation.replay}, \lean{Oracle.nonreveal_local_information}, \lean{Oracle.old_noisy_information}\\
\Cref{lem:one} & \lean{Disclosure.Path.one_disclosure}\\
\Cref{lem:loads} & \lean{Disclosure.Load.Trace.hidden_load_lt_two}, \lean{Disclosure.Load.Trace.totalWeight_le_two_ordinary}\\
\Cref{lem:potential} & \lean{Disclosure.Forest.HiddenPath.actual_potential_drift}, \lean{Oracle.expected_energy_le_two_links}\\
\Cref{lem:counting} & \lean{Oracle.State.Valid.disclosureJ_le_levelWeight}, \lean{Oracle.expect_ordinaryWeightBound_le}, \lean{Oracle.expect_terminalCountBound_le}\\
\bottomrule
\end{tabular}
\caption{Lean declarations corresponding to the results of this paper.}
\label{tab:lean}
\end{table}

\paragraph{Presentation differences.} The formal proof follows the argument of this
paper step by step, but some definitions are phrased differently for convenience.
The enhanced world samples a product bit and a retention bit for every pair in
advance, and the observer reads them as needed. The posterior invariant
(\cref{lem:posterior}) is stated in unnormalized form, which also covers records of
probability zero, and exact products are handled by a change of variables on the
sign coordinates. The extra-disclosure rule and the load updates are the same as
in \cref{sec:oracle}; the endpoint conventions of the protocol (which endpoint is
called the child) are fixed by the representation of unordered pairs.
Measurability conditions, which this paper mostly leaves implicit, are stated
explicitly in the formalization; for instance, its version of
\cref{lem:twopoint} assumes that the target of the output is a measurable
function of the coins, which holds for both targets that we consider.

\end{document}